\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdfauthor={Kunal Tyagi},pdftitle={Spectral coupon comparison and alignment},
pdfsubject={Worst-case relative optimism of orthogonal fits}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\op}{\mathrm{op}}

\newcommand{\cF}{\mathcal F}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\T}{\mathsf T}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\spanm}{\operatorname{span}}

\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Spectral coupon comparison and\\[2pt] the critical window for alignment\par}
\vspace{.65em}
{\large Kunal Tyagi\par}
{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}\qquad 1 January 2027}
\end{center}

\begin{abstract}
How many directions of a random positive semidefinite sum can be nearly absent? For bounded rank-one increments with scalar conditional second moment, we identify the expected characteristic polynomial of a related contraction product with a coupon generating function. A scaled geometric estimate converts this identity into lower-tail bounds at every threshold. We give extensions for heterogeneous moments and block observations. For orthogonal alignment of unit vectors, at batch size $k=\Lambda(\log r+c+o(1))$ the worst fraction of population error hidden by refitting tends to $1-\exp(-e^{-c})$, where $r$ is input rank and $\Lambda$ maximum leverage. The curve persists in full dimension even with exactly constant residual norm. It disappears for positive loss bounded away from zero or a well-conditioned full-rank input moment. Proper rotations exhibit a distinct obstruction. At fixed offsets the positive correction to the coupon probability has order $\sqrt{\Lambda/k}$, improving to $\Lambda/k$ under a small-loss cap. A separate fixed-law expansion distinguishes training from held-out transfer at a singular cross moment. We test bias corrections on paired language representations.
\end{abstract}

A batch of coordinate observations can miss entire directions. With nonorthogonal observations a direction can be present and yet so weakly constrained that it is nearly free for a fitted model. A rank calculation overlooks this possibility, while a fixed-fraction eigenvalue bound can lose the transition altogether. We first compare all small eigenvalue counts to missed labels in a classical coupon experiment. We then ask what an optimizer can actually do with a weak direction. The nonlinear application shows why the physical geometry matters even when the distribution of leverage scores is fixed.

The product calculation is a conditional rank-one instance of characteristic coefficient averaging related to multiplicative finite free convolution \cite{mss}. Our geometric bound uses the sequential union bound argument \cite{gao,od}. The ensuing comparison is most useful near coverage. It complements smoothly varying minimum-eigenvalue estimates such as \cite{comparison}. We do not claim it improves those bounds in bulk regimes.

\section{Spectral coupon comparison}\label{sec:product}

Let $a_i$ be adapted random vectors in $\R^r$, with $\|a_i\|^2\le\alpha\le1$, $\alpha>0$, and
$\E[a_i a_i^\T\mid\cF_{i-1}]=I/\Lambda$. For $0<\beta\le1$ define
\[
 S_m=\sum_{i=1}^m a_i a_i^\T,\quad P_i=(I-\beta a_i a_i^\T)^{1/2},\quad
 C_m=P_m\cdots P_1,\quad C_0=I .
\]
Put $J_t=\#\{\lambda_i(S_m)\le t\}$ counting multiplicities, and
$c(u)=1/(1+\sqrt{1-u})$. In a draw from $n$ named coupons and a blank, each named coupon has probability $1/H$, where $H\ge n$. Write $N_{n,H}(m)$ for the number missing after $m$ independent draws, $p_{n,H}(m)=\Pp(N_{n,H}(m)>0)$.

\begin{theorem}[Product identity and global tail]\label{th:product}
For any real $z$,
\begin{equation}\label{eq:pgf}
  \E\det(I+(z-1)C_m^\T C_m)=\E z^{N_{r,\Lambda/\beta}(m)}.
\end{equation}
For $t\ge0$ and $1\le j\le r$, with $d_\beta=\beta c(\beta\alpha)^2t$,
\begin{equation}\label{eq:many}
 \Pp(J_t\ge j)\le
 \inf_{\beta\in(0,1]:\,d_\beta<1}
 \left(\frac{1+d_\beta}{1-d_\beta}\right)^{2j}
       \Pp(N_{r,\Lambda/\beta}(m)\ge j).
\end{equation}
At $t=0$ the bound with $\alpha=1$ is attained for all $j$ simultaneously by coordinate draws of probability $1/\Lambda$ each with zero otherwise.
\end{theorem}
\begin{proof}
Conditional on the past let $K=C_{i-1}^\T C_{i-1}$ and $v=\sqrt\beta C_{i-1}^\T a_i$. Then
$C_i^\T C_i=K-vv^\T$ and $\E[vv^\T\mid\cF_{i-1}]=\beta K/\Lambda$.
For any $j$-element index set $A$,
\[
 \det(K_{AA}-v_Av_A^\T)
 =\det K_{AA}-v_A^\T\operatorname{adj}(K_{AA})v_A .
\]
Its conditional expectation is $(1-j\beta/\Lambda)\det K_{AA}$, including singular blocks. Iterating, summing over principal minors and expanding the coupon generating function give the same polynomial
$\sum_{j=0}^r\binom rj(z-1)^j(1-j\beta/\Lambda)^m$, proving \eqref{eq:pgf}.

For any unit $u$ set $u_0=u$, $u_i=P_i u_{i-1}$, $f=1-\|C_m u\|^2$. Spectral calculus gives
$0\preceq I-P_i\preceq c(\beta\alpha)(I-P_i^2)$. Therefore
\begin{align*}
 1-\sqrt{1-f}
 &\le 1-\langle u,C_m u\rangle
 =\sum_i\langle u,(I-P_i)u_{i-1}\rangle\\
 &\le c(\beta\alpha)\sqrt{\beta(u^\T S_m u)
      \sum_i u_{i-1}^\T(I-P_i^2)u_{i-1}}
 =c(\beta\alpha)\sqrt{\beta(u^\T S_m u) f}.
\end{align*}
For $u^\T S_m u\le t$ and $d_\beta<1$, dividing out $1-\sqrt{1-f}$ after squaring gives $\|C_m u\|\ge(1-d_\beta)/(1+d_\beta)$, also true for $f=0$. Thus on $J_t\ge j$ at least $j$ squared singular values exceed or equal the square of this ratio by the min--max principle.

Conditionally on the rows form a sum of independent Bernoulli variables with probabilities the squared singular values of $C_m$. This spectral representation also occurs in determinantal processes \cite{hkpv}. Its generating function is the determinant in \eqref{eq:pgf}, hence unconditionally it has the missing-count law. The probability of at least $j$ successes is at least the product of the $j$ largest parameters. Averaging proves \eqref{eq:many}. The coordinate example has nullity equal to the number missing.
\end{proof}

\smallhead{Scope and sharpness.}
Small enough $\beta$ is admissible at every finite $t$. The optimized bound can still exceed one. Even $\beta=1$ works up to $t<1$ at $\alpha=1$. The weaker linear comparison
$I-C_m^\T C_m\preceq 4\beta c(\beta\alpha)^2 S_m$ follows by $1-\sqrt{1-f}\ge f/2$. In particular for $t<1/4$ one may use $p_{r,\Lambda}(m)/(1-4t)$ for the minimum. No universal factor below four holds in the unscaled pointwise comparison for arbitrary words. For alternating $a_i=(\eta,\pm\sqrt{1-\eta^2})$ and $u=e_1$, at $\beta=1$ successive projections yield
$\|C_m u\|^2=(1-\eta^2)(1-2\eta^2)^{2m-2}$. Thus $f/(u^\T S_m u)\to4-3/m$ as $\eta\to0$. This is the sharp qubit example for the sequential union bound \cite{gao,od}. It concerns the deterministic inequality, without asserting sharpness of the probabilistic tail away from zero.

\subsection{Unequal covariance and higher-rank increments}

\begin{proposition}[A conditional moment hierarchy]\label{prop:block}
Replace $a_i a_i^\T$ throughout by adapted $0\preceq W_i\preceq\alpha I$, and let $S_m=\sum_i W_i$. For every past-measurable $r$-by-$j$ isometry $U$, suppose
\[
 \E\left[\det(I_j-\beta U^\T W_i U)\mid\cF_{i-1}\right]\le\theta_{ij}
\]
for deterministic $\theta_{ij}\ge0$. Then for $d_\beta<1$,
\[
 \Pp(J_t\ge j)\le
 \left(\frac{1+d_\beta}{1-d_\beta}\right)^{2j}
 \binom rj\prod_{i=1}^m\theta_{ij}.
\]
If the hypothesis is an equality for every dimension $j$, then the expected generating polynomial has coefficients $\binom rj\prod_i\theta_{ij}$ in powers of $z-1$.
\end{proposition}
\begin{proof}
A principal minor of order $j$ is a squared volume of $j$ columns of $C_{i-1}$. If nonzero, multiplication by $P_i$ scales it by $\det(I_j-\beta U^\T W_i U)$, where $U$ is an orthonormal basis of their span obtained by Gram--Schmidt. Zero volumes stay zero. Sum and iterate. On the event in question at least one product of $j$ squared singular values meets the lower bound from Theorem~\ref{th:product}, whose geometric proof did not use rank one.
\end{proof}

\smallhead{Non-isotropic inputs.}
For conditional moments of rank-one updates $M_i=\E[W_i\mid\cF_{i-1}]$ with deterministic eigenvalues $\nu_{i,1}\le\cdots\le\nu_{i,r}$, take $\theta_{ij}=1-\beta\sum_{l\le j}\nu_{i,l}$ by the variational trace formula. Lower bounds on the partial sums suffice. In contrast, an exact coupon law using the mean eigenvalues alone fails. For $r=2$, $\beta=1$, and $m=3$, draw $e_1,e_2$ with probabilities $p,1-p$, or draw $(\sqrt p,\pm\sqrt{1-p})$ with fair signs. Both means of the outer products are $\diag(p,1-p)$ and every norm is one. The expected trace of $C_3^\T C_3$ is $p^3+(1-p)^3$ in the coordinate case and $(p^2+(1-p)^2)^2$ in the other, by multiplying overlaps of successive projection lines. These differ, for instance at $p=3/4$.

\smallhead{Rank-$s$ updates.}
For rank at most $s$ the same partial-sum formula with $\beta$ replaced by $\beta/\min(j,s)$ is valid as an upper bound. Indeed $1-\det(I-X)$ dominates $\lambda_{\max}(X)$ and hence the trace divided by the rank bound. If instead each fresh $W_i$ is a Haar-rotated rank-$s$ projection, the expected compressed determinant is constant in $U$. Summing over coordinate subspaces and using the spectrum of $I-\beta W_i$ gives
\[
 \theta_j=\binom rj^{-1}\sum_l\binom sl\binom{r-s}{j-l}(1-\beta)^l.
\]
This is the probability that a fixed $j$-set escapes a uniform $s$-subset whose elements are each marked independently with probability $\beta$. Thus the \emph{exact} count comparison \eqref{eq:many} holds with the corresponding missing count under independent group draws in place of the single coupons. More generally, conditional equality of these compressed determinants suffices. The first moment alone cannot do this. In dimension two take $W=I$ or zero with equal probabilities, or always $W=I/2$. At one step their means agree, but their nullity distributions and expected determinants at $z=0,\beta=1$ differ.

\smallhead{An exact support-sensitive alternative.}
For a finite iid support, let $H$ range over spans of subsets of the vectors. Starting at the zero subspace, transfer the mass of $H$ to $H+\spanm(a)$ with the sampling probability of each $a$. This finite recursion is exact for the span by induction. Put
\[
 b_*=\min_{B\text{ a basis from the support}}\lambda_{\min}
              \left(\sum_{a\in B}aa^\T\right)>0.
\]
For $t<b_*$, loss of full rank is exactly $\{\lambda_{\min}(S_m)\le t\}$ because a full sample contains a basis. If every $r$ distinct support elements form a basis, one merely counts distinct labels at this threshold. This closes the numerical gap in Table~\ref{tab:products} using geometry beyond the conditional mean. Enumerating all bases or spans can be expensive.

\subsection{Three consequences and their limits}

\smallhead{Injectivity.}
Take a matrix with orthonormal columns and nonzero row vectors $v_i^\T$. Draw a row with probability $\pi_i=\|v_i\|^2/r$, rescaling it to $a_i=v_i/\|v_i\|$. The conditional second moment is $I/r$, even with fresh designs chosen from the past. At the coordinate design all bottom-nullity tails are simultaneously maximal. Theorem~\ref{th:product} controls the smallest singular values beyond exact rank, with $\Lambda=r$.

\smallhead{A linear prediction guarantee.}
In whitened coordinates $w_i=\sqrt\Lambda a_i$, consider responses $w_i^\T b+\xi_i$ with conditional noise mean zero and conditional covariance $\sigma^2 I$ across rows. On $\lambda_{\min}(S_m)>t>0$, least squares is unique and its conditional squared parameter error in expectation is
$\sigma^2\tr(S_m^{-1})/\Lambda\le\sigma^2 r/(\Lambda t)$. This is also excess prediction error against an independent isotropic test row. The event has the failure bound \eqref{eq:many}, without a small-ball assumption. It does not control unconditional inverse moments. In dimension one a bounded design with an atom arbitrarily near zero and a fixed second moment can have arbitrarily large inverse expectation from the event that every draw hits that atom.

\smallhead{Inverse sketches.}
For a sketched Gram matrix $G=(\Lambda/m)A^{1/2}S_m A^{1/2}$ with $A\succ0$, set the inverse to zero when $\lambda_{\min}(S_m)\le t$. The whitened retained inverse has norm at most $m/(\Lambda t)$. More explicitly, for a fixed $u$, Cauchy--Schwarz and $\E\|((\Lambda/m)S_m-I)u\|^2\le(\Lambda/m)\|u\|^2$ by martingale orthogonality give
\[
 \left\|\E[A^{1/2}G^{-1}_{\rm kept} A^{1/2}]-I\right\|_{\op}
 \le \Pp(\lambda_{\min}(S_m)\le t)+\frac{\sqrt{m/\Lambda}}{t}.
\]
The event term accounts for discarded draws. This proves stability. It does not give unbiasedness in the sense of \cite{inverse}. Even on coordinate draws, singular samples have positive probability.

One can achieve exact unbiasedness by paying for independent restarts. This uses an adjugate identity related to volume rescaling \cite{volume}. Write $H=mG=\sum x_i x_i^\T$ with $x_i=\sqrt\Lambda A^{1/2}a_i$, and assume $m\ge r$. Then
\[
 \E\det H=(m)_r\det A,\qquad
 \E\operatorname{adj}H=(m)_{r-1}\operatorname{adj} A ,
\]
where $(m)_j=m!/(m-j)!$. Indeed apply Cauchy--Binet to each minor with row and column sets of size $j$. In each product of two determinants of selected observations, the last selected vector appears bilinearly. Integrate backwards using its conditional second moment $A$, just as for independent observations. In the two permutation expansions each fixed first permutation gives the same minor of $A$ after summing the second with signs. Thus each subset contributes $j!$ times that minor.

Given a known bound $D\ge\det H$ with $D>0$, independently regenerate sketches until accepting one with probability $\det H/D$. A row norm bound $B$ allows $D=(mB^2/r)^r$ by the arithmetic--geometric mean inequality. If $N$ counts trials and $H_0$ is a separate independent sketch, then
\[
 \E\left[\frac{(m-r+1)N}{D}\operatorname{adj}H_0\right]= A^{-1}.
\]
Indeed $\E N=D/((m)_r\det A)$. Moreover, writing $p_t$ for the upper bound in \eqref{eq:many} at $j=1$, the acceptance probability is at least $(1-p_t)(\Lambda t)^r\det A/D$ whenever $p_t<1$, by determinant monotonicity. The adjugate retains rank-$(r-1)$ contributions even for discrete data. The cost can grow exponentially, and this argument offers no competitive variance guarantee.

\section{How much error survives refitting?}

Consider a diagnostic for comparing two learned representations. On each random batch it finds the best orthogonal map between the paired vectors and reports the average squared residual. The map may change from batch to batch. How much of the best population residual must the diagnostic retain?

At the center of the transition the batch must retain at least $1/e-o(1)$ of the population loss in expectation. This limit is attainable. A particularly informative example encodes a tiny common discrepancy in every input row. Any missing label frees a rotation that explains this discrepancy throughout the batch. The effect can persist in full dimension, but that case requires poor conditioning.

\subsection{Setup}

Let $(x,y)$ have a Borel probability law $P$ on pairs of real unit vectors in $\R^d$. We allow reflections. Write
\[
 L=\min_{Q\in O(d)}\E\|Qx-y\|^2,\qquad
 L_k=\E\left[\min_{Q\in O(d)}\frac1k\sum_{i=1}^k\|Qx_i-y_i\|^2\right]
\]
for $k$ independent draws from $P$. The expectation in $L_k$ includes the rows used to fit the map. Throughout we retain the given pairing. For the input second moment put
\[
 A=\E xx^\T,\qquad r=\rank A,\qquad
 \lambda=\lambda_{\min}^+(A),\qquad
 \Lambda=\max_{x\in\operatorname{supp} P_X}x^\T A^\dagger x .
\]
The dagger denotes the Moore--Penrose inverse. Averaging the leverage gives $\Lambda\ge r$. We use natural logarithms. For $r\ge2$ let
\[
 F(r,\Lambda,k)=\sup_P(1-L_k/L),\qquad
 F_{\rm small}(r,\Lambda,k)=\sup_{P\,:\,L\le\lambda/4}(1-L_k/L).
\]
Both suprema range over arbitrary finite dimensions and Borel laws with the specified exact $r,\Lambda$ and $L>0$. When $L=0$, the same population solution fits every sample exactly. The minima exist by compactness and continuity, and the empirical value is measurable by minimizing over a countable dense set via an infimum. For positive loss both gaps are in $[0,1]$ since one can use a population solution on every sample.

\begin{theorem}[Critical window]\label{th:window}
As $r\to\infty$, uniformly in $\Lambda\ge r$ and integers $k\ge1$,
\begin{align*}
 F(r,\Lambda,k)&=1-\exp(-r e^{-k/\Lambda})+O((\log r)^{-1/2}),\\
 F_{\rm small}(r,\Lambda,k)&=1-\exp(-r e^{-k/\Lambda})+O((\log r)^{-1}).
\end{align*}
In particular, if $k/\Lambda-\log r\to c\in\R$, both limits equal $1-\exp(-e^{-c})$. The second conclusion still holds with any smaller strictly positive upper bound on $L/\lambda$ in place of $1/4$, even one varying with the parameters.
\end{theorem}

The leading threshold follows directly. For fixed $0<a<1$, at $k/\Lambda\le(1-a)\log r$ the exponent $r e^{-k/\Lambda}\ge r^a$ diverges, so both worst-case gaps approach one. At $k/\Lambda\ge(1+a)\log r$ it is at most $r^{-a}$, so both approach zero. The offsets of constant order resolve the transition between these regimes.

Use the coupon notation of Section~\ref{sec:product} and set $h=k/\Lambda$.

\begin{theorem}[Finite comparison]\label{th:comparison}
For $r\ge2$, $\Lambda\ge r$ and $h\ge1$, the following bounds hold
\begin{align}
 p_{r-1,\Lambda}(k-1)\ \le\ F(r,\Lambda,k)
   &\le p_{r,\Lambda}(k-1)+200 h^{-1/2},\label{eq:general}\\
 p_{r-1,\Lambda}(k-1)\ \le\ F_{\rm small}(r,\Lambda,k)
   &\le p_{r,\Lambda}(k-1)+4100 h^{-1}.\label{eq:small}
\end{align}
The lower bounds hold for every $k\ge1$. If $\Lambda=r$, they hold with $r$ named coupons. The two coupon probabilities differ by at most $(1-1/\Lambda)^{k-1}$.
\end{theorem}

The shift by one observation is deliberate. On a poor sample we bound the gain by the empirical loss of the population solution. A row contributing most of that loss can also affect the conditioning. Deleting it before bounding the probability of poor conditioning yields $k-1$ independent draws. In the lower bound, one row carries the discrepancy and the other $k-1$ rows decide whether it can be hidden.

\subsection{Prior work and proof strategy}

The orthogonal Procrustes solution is classical \cite{schon}. Pospisil et al.\ \cite{shape} identified substantial finite-sample bias in the shape distance of neural representations and proposed a moment estimator. Our target is the expectation of the optimized in-sample cost itself, expressed relative to an unknown and potentially very small population minimum. We include empirical comparisons to held-out scoring and a blocked moment estimator in Section~\ref{sec:models}.

A fixed-fraction lower bound on the input covariance becomes costly. The matrix Chernoff exponent \cite[Corollary 5.2]{tropp} for the lower tail at fraction $b\in(0,1)$ yields
\[
 r\exp\{-h(1-b+b\log b)\}.
\]
At $h=\log r+O(1)$ this expression grows for every fixed $b>0$. Even an estimate at zero with prefactor $r$ would only recover a first-moment bound in the window. The exact coverage curve is more informative.

Erd\H os and R\'enyi \cite{erdos} give the classical coupon limit. Repeated basis vectors already witness the need for logarithmic oversampling in covariance estimation \cite{comparison}. Mourtada \cite{mourtada} treats lower tails of empirical covariance under small-ball assumptions, which can fail for the discrete examples here. Derezi\'nski et al.\ \cite{inverse} analyze a related bias problem for inverses of sketches. These results motivate looking closely at weak sample directions.

We use two additional steps. Section~\ref{sec:product} compares near-singularity of arbitrary frames directly to coupon counts. The proof uses an elementary rank-one instance of characteristic coefficient averaging related to multiplicative finite free convolution \cite{mss}, together with a sequential union bound \cite{gao,od}. Sections~\ref{sec:square}--\ref{sec:upper} bound the remaining gain without a fixed conditioning threshold. Completing a square makes the part of the population residual that can improve the fit controllable by the population loss itself. Mixed moments then suppress the contribution from partially covered directions. Sections~\ref{sec:lower} and \ref{sec:limit} prove attainability and the uniform limit.

\section{Controlling the gain from a new map}\label{sec:square}

Return to iid paired rows. Apply the transpose of a population minimizer to every output. By the polar decomposition, we may take identity to be optimal with $M=\E yx^\T$ symmetric positive semidefinite. This is valid for singular cross moments, since an orthogonal factor can be extended on the null spaces. Both $M$ and $R=M-A$ annihilate the kernel of $A$ on the right, and also on the left by symmetry.

All input coordinates in inverses and whitened matrices below are restricted to the range of $A$. A map from the range to the output space may be rectangular. Define
\[
 e=y-x,\quad w=A^{-1/2}x,\quad
 W=A^{-1/2}RA^{-1/2},\quad D=(-W)_+,
\]
where the positive part replaces negative eigenvalues by zero. Then $\E\|e\|^2=L$, $\E ww^\T=I$, $\|w\|^2\le\Lambda$ and $I+W\succeq0$, so $0\preceq D\preceq I$. We will use
\begin{equation}\label{eq:budget}
 \tr(A D^2)\le\tr(A W^2)
   =\|R A^{-1/2}\|_F^2
   =\|\E ew^\T\|_F^2\le L.
\end{equation}
The first inequality follows from $D^2\preceq W^2$. The last is Bessel's inequality applied to each coordinate of $e$ with the orthonormal family of scalar functions $w_1,\ldots,w_r$ in $L^2(P)$. In particular,
\begin{equation}\label{eq:curv}
 \|W\|_{\op}\le\sqrt{L/\lambda},\qquad
 L\le\lambda/4\quad\Longrightarrow\quad D\preceq I/2.
\end{equation}

Let $Q$ minimize the empirical loss, $\Delta=Q-I$ and $U=\Delta A^{1/2}$. Set
\[
 B=\frac1k\sum_i w_i w_i^\T,\qquad T=I-B,\qquad
 Z=\frac1k\sum_i e_i w_i^\T-\E ew^\T,\qquad V=UD.
\]
The residual moment $Z$ and sample covariance $B$ use the same rows. Let $G$ denote the empirical improvement of $Q$ over identity. Then
\begin{equation}\label{eq:gain}
 0\le G\le\frac1k\sum_i\|e_i\|^2,\qquad \E G=L-L_k .
\end{equation}

\begin{lemma}[A square completion]\label{lem:square}
On samples with $B$ invertible,
\begin{equation}\label{eq:square}
 G\le\|(V+Z)B^{-1/2}\|_F^2-\tr(UDU^\T).
\end{equation}
The subtraction is at least $\|V\|_F^2$, and at least $2\|V\|_F^2$ when $D\preceq I/2$. For any positive semidefinite matrix $J$ on the input range, even one chosen after observing the sample,
\begin{equation}\label{eq:fixed}
 \tr(VJV^\T)\le4\tr(DAD J).
\end{equation}
\end{lemma}

\begin{proof}
With $\langle\cdot,\cdot\rangle_F$ the Frobenius inner product, the loss expansion gives
\[
 G=2\langle\Delta,R\rangle_F+2\langle U,Z\rangle_F-\tr(UBU^\T).
\]
Orthogonality gives $\Delta+\Delta^\T=-\Delta^\T\Delta$. By symmetry of $R$ the first term is $-\tr(UWU^\T)$. Using $-W\preceq D$ yields
\begin{align*}
 G&\le-\|UB^{1/2}\|_F^2+2\langle U,V+Z\rangle_F-\tr(UDU^\T)\\
 &=\|(V+Z)B^{-1/2}\|_F^2-\tr(UDU^\T)
    -\|UB^{1/2}-(V+Z)B^{-1/2}\|_F^2 .
\end{align*}
The subtraction bounds follow from $D^2\preceq D$ or $2D^2\preceq D$, respectively. Finally, $\|\Delta\|_{\op}\le2$ implies $V^\T V\preceq4DAD$, which proves \eqref{eq:fixed}.
\end{proof}

A direct estimate of the inverse norm in \eqref{eq:square} would be expensive. In the window a coordinate observed exactly once gives an eigenvalue of $B$ of order $1/h$. Instead we will estimate the two terms $V$ and $Z$ on those weak directions. Equation~\eqref{eq:fixed} replaces the optimizing rotation by a fixed positive matrix of trace at most $4L$. The centered term $Z$ needs a separate calculation because of its dependence on $B$.

\section{Mixed moments of the residual and the design}\label{sec:moments}

\begin{lemma}\label{lem:mom}
For $h\ge1$ and $j=1,2,3$,
\begin{equation}\label{eq:mom}
 \E T^{2j}\preceq C_j h^{-j}I,\qquad
 \E\|Z T^{j-1}\|_F^2\le C_j L h^{-j},
\end{equation}
where one may take $C_1=1$, $C_2=8$ and $C_3=150$.
\end{lemma}

\begin{proof}
Put $X_i=I-w_i w_i^\T$. These centered symmetric matrices satisfy
\[
 \|X_i\|_{\op}\le\Lambda,\qquad \E X_i^2\preceq\Lambda I,\qquad
 \E X_i^4\preceq\Lambda^3 I .
\]
Indeed $(w_i w_i^\T)^2\preceq\Lambda w_i w_i^\T$ and $X_i^4\preceq\Lambda^2X_i^2$. For the residual consider $Y_i=e_iw_i^\T-\E ew^\T$. For the covariance consider $Y_i=u^\T X_i$ for each fixed unit vector $u$. Both are centered and
$\E\|Y_i\|_F^2\le\Lambda b$, with $b=L$ or $b=1$, respectively. We prove
\[
 \E\|\bar Y\bar X^{j-1}\|_F^2\le C_j b h^{-j},
\]
where bars denote sample means. This gives both claims as $\bar X=T$ and $\|u^\T T^j\|^2=u^\T T^{2j}u$.

Only different rows are independent. Write $\E_i$ for integration over row $i$ with any other rows fixed. For a matrix $K$ which may depend on the same row,
\begin{equation}\label{eq:dual}
 \|\E_i K X_i\|_F^2\le\Lambda\,\E_i\|K\|_F^2,\qquad
 \|\E_i K X_i^2\|_F^2\le\Lambda^3\,\E_i\|K\|_F^2.
\end{equation}
For example, testing the first expectation against a fixed unit Frobenius matrix $J$ gives $\E_i\langle K,JX_i\rangle_F$, to which we apply Cauchy--Schwarz and $\E_i\|JX_i\|_F^2\le\Lambda$. The same calculation with $X_i^2$ proves the second inequality.

\smallhead{One and two factors.}
Independence and centering immediately give the first bound. In $\sum_{i,j}Y_iX_j$, the off-diagonal sum has expected squared norm at most $2k^2\Lambda^2 b$. Two off-diagonal summands are orthogonal in expectation unless their unordered index sets agree. Each summand costs at most $\Lambda^2 b$ in mean square. The diagonal sum has variance at most $k\Lambda^3 b$ and squared mean at most $k^2\Lambda^2 b$ by \eqref{eq:dual}. Bounding the square of a sum by twice the sum of squares, dividing by $k^4$ and using $k\ge\Lambda$ gives $C_2=8$.

\smallhead{Three factors.}
Expand $\sum_{i,j,l}Y_iX_jX_l$ into five sums according to equalities among the indices. We bound their expected squared norms before dividing by $k^6$.

For three distinct indices, only permutations of a given triple can pair in the squared norm. Independent multiplication by each $X$ costs at most a factor $\Lambda$ in mean square. The total for this sum is at most $6k^3\Lambda^3 b$.

For two distinct indices, let $i$ denote the repeated one and $j$ the singleton. Each of the three kernels
\[
 H(i,j)=Y_iX_iX_j,\qquad Y_jX_i^2,\qquad Y_iX_jX_i
\]
is centered over $j$ for fixed $i$. Each obeys
\[
 \E\|H(i,j)\|_F^2\le\Lambda^4 b,\qquad
 \E\|g(j)\|_F^2\le\Lambda^3 b,\quad g(j)=\E_i H(i,j).
\]
For the first kernel, average over the independent final factor to obtain the first estimate, and use \eqref{eq:dual} on $Y_iX_i$ for the second. For the middle kernel, use the fourth moment bound on $X_i$ for the first estimate and $\|\E X_i^2\|_{\op}\le\Lambda$ for the second. For the last kernel apply the operator norm bound to the final $X_i$ and then integrate over $X_j$ for the first estimate. To bound $g(j)$ use \eqref{eq:dual} with $K=Y_i X_j$ and then integrate over $j$.

For each kernel the sum of the projections $(k-1)\sum_j g(j)$ has expected squared norm at most $k^3\Lambda^3 b$. The centered kernel $H(i,j)-g(j)$ has zero conditional mean in either variable. Only identical or reversed pairs contribute to the expected squared norm of its sum, costing at most $2k^2\Lambda^4 b$. Thus the total for each two-index pattern is bounded by $6k^3\Lambda^3 b$.

Finally the all-equal sum $\sum_i Y_i X_i^2$ has variance at most $k\Lambda^5 b$ and squared mean at most $k^2\Lambda^4 b$ by \eqref{eq:dual}. Together these cost at most $2k^3\Lambda^3 b$. Combining the five sums by Cauchy--Schwarz yields a factor at most $5(6+3\cdot6+2)=130$ before division by $k^6$. This proves the stated estimates.
\end{proof}

\section{Upper comparison}\label{sec:upper}

Fix $0<t\le1/8$ and define the event $\mathcal B=\{\lambda_{\min}(hB)\le t\}$. Since $hB=\sum_i w_iw_i^\T/\Lambda$, Theorem~\ref{th:product} applies to $a_i=w_i/\sqrt\Lambda$. Conditional on any one paired observation, removing its positive semidefinite summand can only decrease the smallest eigenvalue. The other $k-1$ rows retain their original distribution. Equation~\eqref{eq:gain} therefore gives
\begin{equation}\label{eq:bad}
 \E[G\ind_{\mathcal B}]
 \le \frac1k\sum_i\E\left[\|e_i\|^2
       \Pp(\mathcal B\mid x_i,y_i)\right]
 \le L\,\frac{p_{r,\Lambda}(k-1)}{1-4t}.
\end{equation}
This bound scales with the population loss even if that loss is carried by exceptionally rare observations.

\subsection{All laws}

On $\mathcal B^c$, write $J$ for the spectral projector of $B$ on eigenvalues below $1/2$ and $K=I-J$. Split the norm in \eqref{eq:square} along $K,J$, and use $\tr(UDU^\T)\ge\|V\|_F^2$. On $K$ we have $B^{-1}\preceq 2I$ and $(B^{-1}-I)_+\preceq2|T|$, as inequalities on that spectral subspace. Consequently
\begin{align*}
 \|(V+Z)K B^{-1/2}\|_F^2-\|VK\|_F^2
 &\le 2\tr(V|T|V^\T)+4\|V\|_F\|Z\|_F+2\|Z\|_F^2.
\end{align*}
The right side is nonnegative and can be integrated over all samples. By \eqref{eq:fixed}, $\|V\|_F\le2\sqrt L$. Testing unit vectors and using Cauchy--Schwarz in Lemma~\ref{lem:mom} gives $\E |T|\preceq I/\sqrt h$. Applying \eqref{eq:fixed} again to the first term and then \eqref{eq:budget} bounds the entire expectation by $O(L/\sqrt h)$.

On $J$, discard the remaining subtraction and use
\[
 \|(V+Z)J B^{-1/2}\|_F^2
 \le(2h/t)\big(\|VJ\|_F^2+\|ZJ\|_F^2\big).
\]
The spectral inequalities $J\preceq16T^4$ and $J\preceq4T^2$ hold on all samples. Hence
\[
 \E\|VJ\|_F^2\le64\tr(DAD\,\E T^4)=O(L/h^2),\qquad
 \E\|ZJ\|_F^2\le4\E\|ZT\|_F^2=O(L/h^2).
\]
The weak subspace thus contributes $O(L/(ht))$. Take $t=1/(8\sqrt h)$. Since $(1-4t)^{-1}\le1+8t$ on the chosen range, \eqref{eq:bad} proves the upper bound in \eqref{eq:general}.

\subsection{A curvature improvement}

If $D\preceq I/2$, let $J$ instead select eigenvalues below $3/4$. The subtraction in \eqref{eq:square} is at least $2\|V\|_F^2$. On $K=I-J$ use
\[
 \|(V+Z)K B^{-1/2}\|_F^2
 \le \tfrac43\left(\tfrac32\|VK\|_F^2+3\|ZK\|_F^2\right).
\]
Only $4\|ZK\|_F^2$ remains after the subtraction for this block, with expectation at most $4L/h$. On $J$ use $J\preceq4^6 T^6$ and $J\preceq4^4 T^4$. Lemma~\ref{lem:mom} now gives
\[
 \E\|VJ\|_F^2+\E\|ZJ\|_F^2=O(L/h^3).
\]
Thus the weak part costs $O(L/(h^2 t))$. Set $t=1/(8h)$ and use \eqref{eq:bad}. This proves the upper bound in \eqref{eq:small} by \eqref{eq:curv}.

The same argument applies whenever the rotated cross moment satisfies $M\succeq\gamma A$ for a fixed $0<\gamma<1$. Then $D\preceq(1-\gamma)I$, and the subtraction is at least $\|V\|_F^2/(1-\gamma)$. Use the cutoff $1-\gamma/2$ and choose $\delta>0$ so $(1+\delta)/(1-\gamma/2)\le 1/(1-\gamma)$. The squared norm bound with coefficients $1+\delta$ and $1+1/\delta$ absorbs the $V$ term. The upper error becomes $O_\gamma(h^{-1})$. This condition is sufficient even when $L/\lambda$ is large.

\subsection{Explicit finite constants}\label{sec:finite}
Let $p_*=p_{r,\Lambda}(k-1)$. For any $0<t<1$ and $h\ge1$, the unrestricted upper estimate just proved admits the following version:
\[
  \min\left\{1,\ p_*\left(\frac{1+t}{1-t}\right)^2+
       \frac{16}{\sqrt h}+\frac2h+\frac{800}{ht}\right\}.
\]
In fact the strong terms cost respectively $8/\sqrt h,8/\sqrt h,2/h$. The weak terms have squared norms divided by $L$ bounded in expectation by $64\cdot8/h^2$ and $4\cdot8/h^2$. Adding root mean squares before squaring gives $(8+2)^2\cdot8=800$ after multiplying by $h/t$ and extracting $1/(ht)$. We used Theorem~\ref{th:product} with $\beta=\alpha=1$. The mixed-moment proof permits $C_3=130$. At curvature $D\preceq I/2$, use the cutoff $2/3$ instead of $3/4$ and the inequality
$\frac32(a+b)^2\le 2a^2+6b^2$. This gives the analogous bound
\[
  \min\left\{1,\ p_*\left(\frac{1+t}{1-t}\right)^2+
       \frac6h+\frac{515970}{h^2t}\right\},
 \qquad 515970=130(2\cdot3^3+3^2)^2.
\]
These are sufficient bounds. Even optimizing over $t$ they can be vacuous for moderate $h$. For example one can take absolute error constants 200 and 4100 respectively in Theorem~\ref{th:comparison}. To see this, use the trivial bound until $\sqrt h>200$ or $h>4100$, respectively. Then choose $t=10/\sqrt h$ or $t=255/h$. For $t\le1/8$ the excess over $p_*$ in the first term is at most $8t$.

\section{A construction for the lower comparison}\label{sec:lower}

We first use a rare dense observation to obtain an explicit lower bound. Set $n=r-1$ if $\Lambda>r$ and $n=r$ if $\Lambda=r$. Let $\rho=n/\Lambda$. Use $n$ active coordinates, one dummy axis if $\rho<1$, and an additional output direction $z$ orthogonal to all inputs. For parameters $p\in(0,1)$ and $0<s<1/\sqrt n$, let $c_s=\sqrt{1-s^2}$. Draw the pair by the following mixture.
\begin{enumerate}
\item With probability $1-\rho$, match the dummy axis to itself. Omit this case when $\rho=1$.
\item With probability $\rho(1-p)$, match a uniformly random active coordinate to itself.
\item With probability $\rho p$, take $x=v$ uniform on $\{\pm 1/\sqrt n\}^n$ in the active coordinates and $y=c_s v+\xi s z$, with $\xi$ a fair independent sign.
\end{enumerate}
These pairs live in dimension $r+1$. The active block of $A$ is $I_n/\Lambda$. When present, the dummy eigenvalue $1-\rho$ is at least $1/\Lambda$. Thus the input rank is $r$, the maximum leverage is exactly $\Lambda$ and $\lambda=1/\Lambda$. The cross moment $M$ is positive semidefinite, so identity minimizes population loss and
\[
 L=2\rho p(1-c_s)>0.
\]
In this construction $L<2(1-\sqrt{1-1/n})\le 2/n$, a structural limitation for macroscopic loss. A polynomial-size support suffices. Replace the sign cube by the rows of any $n$ columns of a Walsh matrix of order $2^{\lceil\log_2 n\rceil}$, divided by $\sqrt n$. Uniformity on those rows gives the same second moment, and every coordinate still has magnitude $1/\sqrt n$.

Suppose exactly one dense observation occurs and at least one active coordinate $j$ is missing among the other rows. Rotate only the plane of $e_j,z$, sending $e_j$ to
\[
 \sqrt{1-ns^2}\,e_j+(\xi s/v_j)z .
\]
The other rows are unchanged. On the dense row the output along $z$ agrees exactly with the target. The remaining squared error is at most
\[
 2(1-c_s)^2+\frac{2}{n}(1-\sqrt{1-ns^2})^2
 \le 2(n+1)s^4 .
\]
The identity loss on this row was $2(1-c_s)\ge s^2$. On all other batches use identity. The probability of exactly one dense row is $k\rho p(1-\rho p)^{k-1}$, and its contribution to the empirical mean carries a factor $1/k$. Consequently
\begin{align*}
 1-L_k/L\ \ge\ &
 (1-2(n+1)s^2)(1-\rho p)^{k-1}\\
 &{}\cdot\Pp(\text{a missing active coordinate}\mid\text{one dense row})
\end{align*}
for $s$ sufficiently small. Given the position of that row, the other $k-1$ draws are independent. Each named coordinate has probability $(1-p)/[\Lambda(1-\rho p)]\le1/\Lambda$ per draw. One obtains these probabilities by independently discarding a portion of ordinary coupon draws, so the conditional probability is at least $p_{n,\Lambda}(k-1)$.

Take $p,s\downarrow0$ for each fixed parameter triple $(r,\Lambda,k)$. Along the sequence $L/\lambda$ tends to zero while remaining positive. This proves the two lower bounds, including the version with a smaller prescribed positive cap on $L/\lambda$. Adding one coupon by assigning it a portion of the blank mass can increase the missing probability by at most its own absence probability $(1-1/\Lambda)^{k-1}$. This completes Theorem~\ref{th:comparison}.

\section{The uniform limit and the region above the window}\label{sec:limit}

\begin{proof}[Proof of Theorem~\ref{th:window}]
For $h\le\frac12\log r$ the expected number missing among $r-1$ coupons is
\[
 (r-1)(1-1/\Lambda)^{k-1}\ \gtrsim\ \sqrt r .
\]
This is uniform because $\Lambda\ge r$ and $k/\Lambda^2=O(\log r/r)$ in this range. The variance is at most the mean, as distinct absence indicators have nonpositive covariance by $1-2/\Lambda\le(1-1/\Lambda)^2$. Chebyshev's inequality gives a lower bound $1-O(r^{-1/2})$ on both worst-case gaps. The proposed curve differs from one by at most $\exp(-\sqrt r)$. For $h\ge 2\log r$ a union bound gives $p_{r,\Lambda}(k-1)\le r e^{-h+1/\Lambda}=O(1/r)$, so the upper comparison proves both claims there.

In the middle range let $m=k-1$ and take independent coupon draws with a Poisson number of observations of mean $u$. The counts for distinct named coupons are independent Poisson variables of mean $u/\Lambda$. Thus the probability of at least one missing is $g_r(u/\Lambda)$ where
\[
 g_r(v)=1-(1-e^{-v})^r .
\]
Use Poisson means $m\pm\Lambda/\log r$. By Chebyshev's inequality the probability that either count falls on the wrong side of $m$ is $O((\log r)^3/\Lambda)$. Monotonicity in the number of draws sandwiches $p_{r,\Lambda}(m)$ between the corresponding values of $g_r$ up to this error. Since $|g_r'(v)|\le1$ for $v\ge0$, replacing both scaled arguments by $h$ costs $O(1/\log r)$. The additional discrepancy from using $r-1$ coupons is $O(r^{-1/2})$ here.

Finally for $0\le x\le1/2$,
\[
 0\le e^{-rx}-(1-x)^r\le r x^2 e^{-rx}=O(1/r),
\]
using $-\log(1-x)-x\le x^2$. Apply this to $x=e^{-h}$ and combine with Theorem~\ref{th:comparison}. The stated critical limits follow by continuity.
\end{proof}

\smallhead{A sharper coupon error at fixed offsets.}
For $h=\log r+O(1)$ the coupon approximation itself has error $O((\log r)/r)$, much smaller than the alignment remainder. One can avoid the shift error of a Poisson sandwich by working directly with factorial moments. Set $u=r e^{-h}=O(1)$, $m=k-1$. The exact no-miss probability is
$\sum_{j=0}^r(-1)^j\binom rj(1-j/\Lambda)^m$. For $1\le j\le r/2$ the ratio of its absolute $j$th term to $u^j/j!$ has logarithm
\[
 \sum_{i=0}^{j-1}\log(1-i/r)+m\log(1-j/\Lambda)+jh .
\]
This is at most $j/\Lambda$ and has magnitude $O(j^2\log r/r)$ by $|\log(1-x)+x|\le x^2$ for $x\le1/2$. The ratio therefore differs from one by the same order. For $j>r/2$ the terms are bounded by $e u^j/j!$ using $1-x\le e^{-x}$, and that exponential tail is negligible. Summing proves the rate by $\sum_j j^2u^j/j!=O(1)$. Replacing $r$ by $r-1$ named coupons only changes the result by $O(1/r)$ here. This estimate is local to bounded offsets. The wider uniform bound above suffices for the full parameter range.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=2.00cm,y=3.44cm,font=\small]
 \foreach \y/\s in {0/0,.25/{.25},.5/{.50},.75/{.75},1/1}{
  \draw[graytext!20] (-2,\y)--(3,\y);
  \node[anchor=east,text=graytext] at (-2.04,\y) {$\s$};}
 \foreach \x in {-2,-1,0,1,2,3}{
  \draw[graytext] (\x,0)--(\x,-.018);
  \node[anchor=north,text=graytext] at (\x,-.022) {$\x$};}
 \draw[graytext] (-2,1)--(-2,0)--(3,0);
 \draw[graytext!65,dashed] (0,0)--(0,1);
 \node[anchor=west,text=navy] at (-2,1.11) {\footnotesize Worst-case fraction of population loss hidden};
 \node[text=graytext] at (.5,-.245) {\footnotesize Scaled batch size $k/\Lambda-\log r$};
 \draw[navy,line width=1.15pt] plot coordinates {(-2.00,0.999382) (-1.95,0.999114) (-1.90,0.998752) (-1.85,0.998270) (-1.80,0.997641) (-1.75,0.996832) (-1.70,0.995805) (-1.65,0.994522) (-1.60,0.992938) (-1.55,0.991008) (-1.50,0.988686) (-1.45,0.985922) (-1.40,0.982668) (-1.35,0.978878) (-1.30,0.974506) (-1.25,0.969510) (-1.20,0.963851) (-1.15,0.957498) (-1.10,0.950420) (-1.05,0.942597) (-1.00,0.934012) (-0.95,0.924657) (-0.90,0.914531) (-0.85,0.903638) (-0.80,0.891991) (-0.75,0.879608) (-0.70,0.866513) (-0.65,0.852738) (-0.60,0.838317) (-0.55,0.823291) (-0.50,0.807704) (-0.45,0.791603) (-0.40,0.775038) (-0.35,0.758060) (-0.30,0.740723) (-0.25,0.723080) (-0.20,0.705184) (-0.15,0.687088) (-0.10,0.668846) (-0.05,0.650507) (0.00,0.632121) (0.05,0.613734) (0.10,0.595392) (0.15,0.577137) (0.20,0.559009) (0.25,0.541044) (0.30,0.523276) (0.35,0.505737) (0.40,0.488455) (0.45,0.471455) (0.50,0.454761) (0.55,0.438391) (0.60,0.422364) (0.65,0.406694) (0.70,0.391395) (0.75,0.376475) (0.80,0.361944) (0.85,0.347807) (0.90,0.334069) (0.95,0.320733) (1.00,0.307799) (1.05,0.295268) (1.10,0.283137) (1.15,0.271405) (1.20,0.260066) (1.25,0.249117) (1.30,0.238551) (1.35,0.228362) (1.40,0.218544) (1.45,0.209089) (1.50,0.199989) (1.55,0.191236) (1.60,0.182821) (1.65,0.174734) (1.70,0.166968) (1.75,0.159513) (1.80,0.152360) (1.85,0.145499) (1.90,0.138921) (1.95,0.132617) (2.00,0.126577) (2.05,0.120793) (2.10,0.115256) (2.15,0.109956) (2.20,0.104885) (2.25,0.100035) (2.30,0.095397) (2.35,0.090963) (2.40,0.086725) (2.45,0.082675) (2.50,0.078806) (2.55,0.075111) (2.60,0.071582) (2.65,0.068213) (2.70,0.064997) (2.75,0.061927) (2.80,0.058998) (2.85,0.056203) (2.90,0.053537) (2.95,0.050994) (3.00,0.048568)};
 \foreach \x/\y in {-1.996986/0.999994,-1.496986/0.997354,-0.996986/0.959615,-0.496986/0.836513,0.003014/0.648929,0.503014/0.458750,1.003014/0.304627,1.503014/0.194487,2.003014/0.121234,2.503014/0.074495,3.003014/0.045386}{
  \draw[clay,line width=.95pt,fill=white] (\x,\y) circle[radius=1.85pt];}
 \draw[navy,line width=1.15pt] (1.03,.90)--(1.34,.90);
 \node[anchor=west,text=navy] at (1.39,.90) {\footnotesize Limiting curve};
 \draw[clay,line width=.95pt,fill=white] (1.18,.765) circle[radius=1.85pt];
 \node[anchor=west,text=clay] at (1.39,.765) {\footnotesize Lower bound, $r=32$};
\end{tikzpicture}
\caption{The solid line is $1-\exp(-e^{-c})$. Circles give the finite lower bound $p_{r,r}(k-1)$ with $r=\Lambda=32$ and $k$ rounded to the nearest integer at half-unit offsets. A finite lower bound can exceed the limiting value.}
\label{fig:critical}
\end{figure}

\smallhead{Above the window.}
The comparison also gives the rate for $h\ge(1+a)\log r$ at any fixed $a>0$, where the coupon term is $o(h^{-1})$ uniformly as $r\to\infty$. Two elementary examples show why the remaining errors in Theorem~\ref{th:comparison} cannot be improved uniformly as functions of $h$ alone.

For completeness, use $n=r-1$ active coordinates of probability $1/\Lambda$ each and a dummy coordinate of the remaining mass. Match the dummy perfectly. On each active coordinate take $x=e_i$, $y=\pm e_i$ with fair signs. The fitted signs can be chosen separately. If $S$ is the sum of signs on one fixed active coordinate, the relative gain is $\E|S|/h$. Independence gives $\E S^2=h$ and $\E S^4\le h+3h^2$. Interpolation yields $\E|S|/h\ge(1+3h)^{-1/2}$.

For the second example take $y=\cos\theta\,e_i\pm\sin\theta\,z_i$, with new mutually orthogonal output axes $z_i$ orthogonal to all inputs and independent fair signs. Choose $\theta>0$ sufficiently small that $L=2n(1-\cos\theta)/\Lambda\le\lambda/4$. Sample means for different coordinates are orthogonal, so each observed input can be mapped along its mean target. For count $N_i>0$ and mean sign $b_i$, the improvement per row in its group is
\[
 2\left(\sqrt{\cos^2\theta+\sin^2\theta\, b_i^2}-\cos\theta\right)
 \ge \sin^2\theta\, b_i^2.
\]
Since $\E[b_i^2\mid N_i]=1/N_i$ on occupancy, division by $L$ gives relative gain at least
\[
 \frac{1+\cos\theta}{2h}\left(1-(1-1/\Lambda)^k\right).
\]
Thus the respective rates above the window are $\Theta(h^{-1/2})$ and $\Theta(h^{-1})$. Section~\ref{sec:spikes} treats the first corrections at fixed offsets.

\section{Full rank, conditioning and orientation}\label{sec:intrinsic}

Write $F_d$ for the same supremum restricted to dimension $d\ge r$, and add a superscript $+$ to require $SO(d)$ in both fits. The small-loss restriction uses the corresponding population loss. Codimension alone does not remove the window.

\begin{theorem}[The intrinsic problem]\label{th:d}
In every $d\ge r$ both expansions of Theorem~\ref{th:window} hold for $F_d$. They also hold for $F_d^+$ if $d>r$. In dimension $r$ the small-loss expansion still holds for $SO(r)$, but its unrestricted supremum tends to one at every fixed offset $h-\log r\to c$.
\end{theorem}
\begin{proof}
When $d>r$ a reflection on the unused input space changes the determinant without changing the fit. Section~\ref{sec:lower} gives the lower bound in any such $d$.

For the full-rank lower bound take $r\ge3$. Start with the lower construction of input rank $r-1$ and leverage $\Lambda-1$, its inputs in the first $r-1$ coordinates and its last output direction $z=e_r$. With a fresh independent fair sign $\zeta$ replace every input by
\[
     x'=\sqrt{1-\delta^2}\,x+\zeta\delta z .
\]
Match ordinary and dummy rows to $x'$ itself. On dense rows leave the target $c_s v+\xi s z$ unchanged. The covariance is block diagonal with top block $(1-\delta^2)A$ and last entry $\delta^2$. Thus each leverage increases \emph{exactly} by one. The cross moment stays positive semidefinite by independent symmetry of the two signs. With $\pi=\rho p$ the dense probability in this smaller construction, take $\delta^2=16\pi s^2$. For fixed $r,\Lambda,k$ and small $p,s$,
\[
 \lambda'=\delta^2,\qquad L'=2\pi(1-c_s\sqrt{1-\delta^2})\sim\pi s^2
 \quad\text{as } p,s\downarrow0 .
\]
In particular $0<L'\le\lambda'/4$. To meet any smaller positive cap on $L'/\lambda'$ replace 16 by a sufficiently large fixed constant before taking limits.

Use the same plane rotation on the event of precisely one dense row and a missing active coordinate. Its operator distance to identity is at most $2\sqrt n\,s$. Each ordinary or dummy row then pays at most $4ns^2\delta^2$ because only its last component moves. On the dense row the altered input differs from the old one by at most $2\delta$. Its new loss after rotation is at most $4(n+1)s^4+8\delta^2=o(s^2)$. The dense identity loss has conditional expectation $L'/\pi$ because the signs are independent of the event. Outside this event use identity. Since $k$ is fixed, dividing the expected gain by $L'$ and taking $p,s\downarrow0$ gives the lower bound $p_{n,\Lambda-1}(k-1)$ with $n=r-1$ or $r-2$. All competitors are proper rotations. In the middle range of the uniform limit replacing $\Lambda$ by $\Lambda-1$ changes $h$ by $O(\log r/r)$ and replacing $r$ by $n$ changes $\log r$ by $O(1/r)$. The same lower-tail argument below that range and the trivial lower bound above it suffice.

For the small-loss upper bound in $SO(r)$ rotate by the transpose of a population proper minimizer. The cross moment is $A+R$ with $\|A^{-1/2}RA^{-1/2}\|_{\op}\le\sqrt{L/\lambda}\le1/2$ by Bessel's inequality, which does not require symmetry. Its determinant is positive by the nonsingular path $A+tR$ for $0\le t\le1$. Thus the population orthogonal optimizer is proper. The sample restriction can only increase cost, so the $O(r)$ bound applies.

Finally use $r-1$ coordinate masses $1/\Lambda$ and the remainder on a dummy coordinate. Set $y=Hx$ for a fixed reflection $H$. The proper-rotation loss is $4/\Lambda$ in the population and $4\min_i N_i/k$ in the batch, for counts $N_i$. Indeed for any improper orthogonal matrix $U$, $\|I-U\|_F^2\ge4$ by its $-1$ eigenvalue, and flipping a lightest coordinate attains the bound. At fixed offset, the expected number of active labels seen exactly once is $(r-1)h(1-1/\Lambda)^{k-1}\sim e^{-c}h$. The two-label probability divided by the squared one-label probability equals
\[
 (1-1/k)(1-2/\Lambda)^{k-2}/(1-1/\Lambda)^{2k-2}=1+o(1).
\]
Hence a singleton occurs with probability tending to one by the second moment method. The minimum divided by $h$ is bounded by $N_1/h$ whose second moments are bounded. Its expectation tends to zero by Cauchy--Schwarz.
\end{proof}

\subsection{When full rank really does remove the window}

\begin{theorem}[Well-conditioned intrinsic law]\label{th:condition}
Suppose $d=r$ and $b^{-1}I\preceq rA\preceq bI$ with $b\ge1$. For $O(r)$, $h\ge1$ and any $L>0$,
\[
       1-L_k/L\le 250 b^4/\sqrt h .
\]
There is no lower bound on residual probability or on $L$. The order in $h$ cannot improve, even at $b=1$.
\end{theorem}
\begin{proof}
Work in physical coordinates with identity optimal and use the local notation
\[
 A_0=rA,\quad C=\frac r k\sum_i x_i x_i^\T,\quad
 U_0=(Q-I)/\sqrt r,\quad H=\frac{\sqrt r}k\sum_i e_i x_i^\T,\quad H_0=\sqrt r\,R.
\]
Then $G=2\langle U_0,H\rangle_F-\tr(U_0 C U_0^\T)$,
$\E\|H-H_0\|_F^2\le L/h$, and $\|H_0\|_F^2\le bL$ by \eqref{eq:budget}. Define $D_0=rA^{1/2} D A^{1/2}$. Then $-rR\preceq D_0\preceq A_0$, $D_0\succeq0$ and $\tr D_0^2\le rbL$.

\smallhead{A weak projector acting on a dependent target.}
Let $J$ select eigenvalues of $C$ below $\tau=1/(2b)$ and $K=I-J$. Conditional on any one paired row, for fixed $u$,
\[
 \E[\|(C-A_0)A_0^{-1}u\|^2\mid x_i,y_i]
       \le(b/h+b^2/h^2)\|u\|^2.
\]
Indeed the unconditioned individual matrix $rxx^\T$ has second moment $r A_0$, and the fixed centered summand has norm at most $r$ before division by $k$. Here $r/k\le1/h$. Using
$Ju=J(A_0-C)A_0^{-1}u+CJA_0^{-1}u$, take the supremum over unit $u$ of the conditional root mean square. The second term costs at most $\tau b=1/2$ times this same supremum. Thus
\[
 \E[J\mid x_i,y_i]\preceq8b^2 I/h .
\]
In particular $\E k^{-1}\sum_i\|Je_i\|^2\le8b^2 L/h$ and $\E\|HJ\|_F^2\le(2+16b^3)L/h$.

\smallhead{Off-diagonal blocks.}
Put $\eta=1/(2\sqrt h)$. The $J$-output part of the linear term, namely $2k^{-1}\sum_i\langle J(Q-I)x_i,Je_i\rangle$, is at most
\[
 \tfrac12\eta\|JU_0 C^{1/2}\|_F^2+2\eta^{-1} k^{-1}\sum_i\|Je_i\|^2 .
\]
Since $U_0$ is normal, $\|KU_0J\|_F=\|JU_0K\|_F$ by subtracting the common squared norm of the diagonal block. The remaining off-diagonal term $2\langle KU_0J,HJ\rangle_F$ is therefore at most
$\tfrac12\eta\|JU_0 C^{1/2}\|_F^2+2(\eta\tau)^{-1}\|HJ\|_F^2$. This transfer across blocks uses the identical physical domain and codomain.

\smallhead{Strong block.}
Write $U_1=U_0K$, $V_1=U_1D_0$, $Z_1=K(H-H_0)K$. At least $(1-\eta)\|U_1 C^{1/2}\|_F^2$ of the quadratic penalty remains.
Orthogonality gives $2\langle KU_0K,H_0\rangle_F=-r\tr(U_1 R U_1^\T)\le \tr(U_1 D_0 U_1^\T)$. Thus the remaining gain is at most
\[
 \frac{\|(V_1+Z_1)C_K^{-1/2}\|_F^2}{1-\eta}
      -\tr(U_1 D_0 U_1^\T),
\]
by completing a square as in \eqref{eq:square}. Here $C_K^{-1}$ denotes the inverse on $K$ extended by zero. Set $C'=C+J(\tau I-C)$. Since $C_K^{-1}\preceq(C')^{-1}$ and $D_0 A_0^{-1} D_0\preceq D_0$, the negative term covers $\tr(V_1 A_0^{-1}V_1^\T)$. Moreover $V_1^\T V_1\preceq4D_0^2/r$. For a fixed unit vector $u$ the resolvent identity gives
\[
 \E\|((C')^{-1}-A_0^{-1})u\|^2
 \le 4b^2\E\|(A_0-C')A_0^{-1}u\|^2\le 24b^4/h .
\]
The last step uses $\E\|(C-A_0)A_0^{-1}u\|^2\le b/h$ and $\E\|J A_0^{-1}u\|^2\le 8b^4/h$. By Cauchy--Schwarz the expected matrix absolute difference is at most $5b^2 I/\sqrt h$.

The expected inverse difference term is now at most $20b^3 L/\sqrt h$ before division by $1-\eta$. Remaining inflation costs at most $4b^2L\,\eta/(1-\eta)$, the cross term at most $8b^{3/2}L/((1-\eta)\sqrt h)$ and the pure noise term at most $2bL/((1-\eta)h)$. Adding the two off-diagonal charges, $16b^2L/(\eta h)$ and $(4+32b^3)L/(\eta\tau h)$, proves the claim. The fair coordinate-sign law on $r$ equally likely basis vectors gives sharp order by the same second and fourth moments as in Section~\ref{sec:limit}.
\end{proof}

\section{A constant residual norm can still attain the window}\label{sec:spikes}

The rarity of the rows in Section~\ref{sec:lower} may suggest that bounded residual kurtosis removes the effect. In fact the discrepancy can be present on every row and have constant size. In the next statements $e_*=y-Q_*x$ for a population optimizer.

\begin{theorem}[Non-spiky residuals]\label{th:flat}
For every $d\ge r$, the expansions of Theorem~\ref{th:window} for $O(d)$ are unchanged even if we impose the equality
\[
              \|e_*\|^2=L\quad\text{almost surely}.
\]
Thus even the smallest possible fourth-moment ratio $\E\|e_*\|^4/L^2=1$ permits the same window. For any $L\ge L_0>0$ and any dimension the relative gap is at most $2/(L_0\sqrt h)$.
\end{theorem}
\begin{proof}
For the last assertion, let $\widehat M$ be the empirical cross moment. The absolute expected gap is at most $2\E\|\widehat M-M\|_*\le2\sqrt{r/k}$ by rank and the Frobenius variance bound $\E\|\widehat M-M\|_F^2\le1/k$. This argument also works for $SO(d)$ by comparing the support functions. The order in $h$ for $O(d)$ is attained at $\Lambda=r$ by the fair sign construction at loss two.

\smallhead{A small shared component.}
Fix all integer parameters and the leverage. First work with $a$ input dimensions and one extra direction $z$. Use $a=r$ and leverage $H=\Lambda$ for $d>r$, and $a=r-1$, $H=\Lambda-1$ for $d=r$. Assume $a\ge2$. We construct random unit vectors $u$ with a label $i\in[a]$ and sign $\sigma$. As $\eta\downarrow0$, the law tends to a coordinate distribution with conditionally fair signs. Crucially there are unit directions $v_j$ such that for every row with label $i\ne j$,
\[
            v_j^\T u=(1+o(1))\eta\sigma .
\]
The errors are uniform on the fixed finite support. The maximum leverage is exactly $H$ for each sufficiently small $\eta$.

We additionally require $\E[\sigma u]=0$ exactly. For $H=a$ let $v={\bf1}/\sqrt a$,
$w_i=(e_i-v/\sqrt a)/\sqrt{1-1/a}$, and set
\[
 d_\sigma=\exp(\sigma(a-1)\eta)/\sqrt a,\qquad
 u_{i\sigma}=\sqrt{1-d_\sigma^2}\,w_i+d_\sigma v.
\]
Choose the label uniformly and independently of the sign, with sign probabilities $d_{-\sigma}/(d_++d_-)$. Then $\E[\sigma d_\sigma]=0$ and $\E d_\sigma^2=d_+d_-=1/a$. As $\sum_i w_i=0$ and $a^{-1}\sum_i w_i w_i^\T=(I-vv^\T)/(a-1)$, we have both $\E[\sigma u]=0$ and $\E uu^\T=I/a$. Take $v_j=e_j$. For $j\ne i$,
\[
 e_j^\T u_{i\sigma}
 =d_\sigma/\sqrt a-\sqrt{1-d_\sigma^2}/\sqrt{a(a-1)}
 =\sigma\eta+O_a(\eta^2).
\]

For $H>a$ take $u_{i\sigma}=(e_i+\eta\sigma{\bf1})/\|e_i+\eta\sigma{\bf1}\|$ and $v_j=e_j$. Set label masses $m_i=w$ for $i<a$, with the remainder on $a$. Choose the conditional plus probabilities $p_i$ by
\[
      \sum_i m_i p_i(u_{i+}+u_{i-})=\sum_i m_i u_{i-}.
\]
This ensures $\E[\sigma u]=0$. The column matrix at $\eta=0$ is $2\diag(m_i)$ so the solution is continuous and near $1/2$ for $w$ in a small closed interval around $1/H$. At $\eta=0$ the maximum leverage equals $1/w$ there since $H>a$. The maximum over atoms is continuous in $w,\eta$. The interval endpoints bracket $H$ for all small $\eta$, hence some $w\to 1/H$ attains $H$ exactly by the intermediate value theorem.

\smallhead{Full dimension and flat loss.}
Put $\delta=0$ in the extrinsic case and $\delta=\eta^2$ in the intrinsic case. With an independent fair sign $\zeta$, put $b=\sqrt{1-\delta^2}$, $s=\eta^4$, and
\[
 x=b u+\delta\zeta z,\qquad T=bz-\delta\zeta u,\qquad
 y=\cos(s)x+\sin(s)\sigma T .
\]
Here $T$ is a unit tangent at $x$. The extra input component in full dimension adds one to leverage and gives least eigenvalue $\delta^2$ for small $\eta$. By independence of $\zeta$ and $\E[\sigma u]=0$, we have $\E[\sigma T x^\T]=0$. Hence $M=\cos(s) A$, identity is optimal and $\|y-x\|^2=L=2(1-\cos s)$ on every atom. Then $L\sim s^2$ and $L/\lambda\to0$. Uniformly, $y-x=s\sigma z+o(s)$.

If any of the first $a-1$ labels (all $a$ when $H=a$) is absent from the entire batch, rotate the plane of $v_j,z$ by angle $s/\eta$ toward $z$. On every observed row the change in the $z$ direction is $s\sigma+o(s)$. The transverse error is $O(s^2/\eta+s\delta/\eta)=o(s)$, taking $\delta=0$ in the extrinsic case. This makes all batch costs $o(s^2)$. On other samples use identity. Thus the supremum is at least $p_{a-1,H}(k)$, or $p_{a,H}(k)$ when $H=a$. The shift by one draw costs at most $1/H$ since coverage can be completed only when exactly one label is missing. The same uniform comparison as in Theorem~\ref{th:d} proves the claim.
\end{proof}

Here missing labels need not be missing directions of the sample covariance in exact arithmetic. A vanishing shared coordinate carries the sign on every row. The rotation exploits that coordinate whenever its much larger ordinary contribution is absent.

\subsection{The first correction inside the window}

The same law collects gains from both missed and fully covered samples. In dimension $d\ge r+1$ use $n,\rho$ as in Section~\ref{sec:lower}. Keep the dummy exact and independent of active geometry. On the active subspace use the isotropic $H=a=n$ construction just given, with $x=u$ and target $\cos(s)u+\sin(s)\sigma z$. Then $L\sim\rho s^2$. If an active label is missing, fit as above. Otherwise define $b_j$ as the mean sign among the $N_j$ observations of active label $j$. Rotate by the exponential of $s(zb^\T-bz^\T)$. On the fixed batch this adds $s b_j z+o(s)$ to an active row of label $j$, and leaves the dummy fixed.

Write $p=p_{n,\Lambda}(k)$. Conditional on each feasible label list, the signs are fair and independent in the limit, giving $\E N_j b_j^2\to1$ given full coverage. The relative contribution of missing batches is the probability of a miss under a draw weighted by its number of active positions. Given the first draw active, this probability is $p_{n-1,\Lambda}(k-1)$. Thus, with $p_{0,\Lambda}=0$,
\[
 F_{\rm small}\ \ge\ p_{n-1,\Lambda}(k-1)+\frac{1-p}{h}.
\]
At fixed offset $c$, the difference between the first term and $p_{r,\Lambda}(k-1)$ is $O_c(1/r)$. Hence
\[
 \liminf h\{F_{\rm small}-p_{r,\Lambda}(k-1)\}\ge \exp(-e^{-c}).
\]
Together with Theorem~\ref{th:comparison} this determines the order $1/h$ of the positive correction under the small-loss cap. This lower limit also holds for $F_{r,\rm small}$. Start the construction at rank $r-1$ and leverage $\Lambda-1$ with the extra direction $z$. Add the independent $\delta\zeta z$ component to every input as in Theorem~\ref{th:flat}, including any dummy. Match the new dummy exactly. Use the tangent target of that theorem on active rows. The $o(s)$ approximations hold uniformly in the missing case, and the full-coverage exponential changes any row by the previous leading term plus $O(s\delta)+o(s)$. The population cost is still asymptotic to the active mass times $s^2$. Thus use the preceding lower bound at $(r-1,\Lambda-1,k)$. At bounded offsets the shift in $h$ is $O((\log r)/r)$, so the coupon approximation of Section~\ref{sec:limit} absorbs the change even after multiplying by $h$. The optimal coefficient does not follow from this argument.

\subsection{Matching order without a loss cap}

The slow correction needs a second degree of freedom. A sign choice on a weak input axis gives fluctuations of order $h^{-1/2}$ if that axis is used on roughly $h$ rows. To keep the missing-label gain, encode whether the sign must change in a tiny component shared by all the ordinary coordinates. The main constraint is to make these two types of rows have the same leverage, including at $\Lambda=r$.

\begin{theorem}[Unrestricted correction]\label{th:uncapped}
Let $k/\Lambda-\log r\to c$ and $r\to\infty$. For the full-rank orthogonal problem,
\[
 \liminf \sqrt h\,\big(F_r-p_{r,\Lambda}(k-1)\big)
                \ \ge\ \frac{\exp(-e^{-c})}{\sqrt\pi}.
\]
Thus the positive correction in the unrestricted problem has order $h^{-1/2}$ even in dimension $r$.
\end{theorem}

\begin{proof}
First build a rank $a=n+2$ law of maximum leverage $a$ at fixed $n\ge1$. Its orthonormal axes are $e_1,\ldots,e_n,d,z$ and $v=\sum_{j=1}^n e_j$. An ordinary row matches a uniform $e_i$ to itself. With probability $q$ use a special row instead. Give it an independent fair sign $\zeta$. Its two types have conditional probabilities $1-g,g$. For $t>0$ small take $\delta=t^2$, $b=\delta\sqrt{1+nt^2}$ and use
\begin{align*}
 A_+:\quad x&=\sqrt{1-\delta^2}\,d+\zeta\delta z,\qquad y=x,\\
 A_-:\quad x&=\sqrt{1-b^2-nt^2}\,d+\zeta(b z-tv),\qquad y=x-2\zeta b z .
\end{align*}
All vectors are unit. We will have $q\to2/a$ and $g\to1/2$.

\smallhead{Calibrating the leverage.}
Put $l=(1-q)/n$, $D=(1-g)(1-\delta^2)+g(1-b^2-nt^2)$ and $Z=(1-g)\delta^2+g b^2$. The determinant of the input moment is
\[
    q^2 D Z\, l^n
      \left(1+\frac{n q}{l}\,g(1-g)t^2\,\frac{\delta^2}{Z}\right).
\]
Indeed the $d$ block is $qD$ and taking the Schur complement of the $z$ block $qZ$ leaves $lI+qg(1-g)t^2(\delta^2/Z) vv^\T$ on the ordinary axes. Maximize log determinant on a closed rectangle around $(2/a,1/2)$ contained in $(0,1)^2$. Uniformly there,
\[
  \log\det A-\log\delta^2
     =2\log q+n\log l+\frac{nq}{l}g(1-g)t^2+O_n(t^4).
\]
The linear terms in $t^2$ from $D$ and $Z/\delta^2$ cancel. The first two terms force all maximizers to have $q\to2/a$. Comparing with $g=1/2$ at the same $q$ forces $g\to1/2$. Hence for small $t$ the maximum is interior. At a stationary point the $g$ derivative gives equal average leverage for the two types, and the $q$ derivative gives the same for ordinary rows, since $d\log\det A=\tr(A^{-1}dA)$. Permutation and sign symmetry give equality within each type. Averaging over the law gives exact leverage $a$ on every atom.

For $\Lambda=r$ take $a=r$. Otherwise take $a=r-1$, mix this law with weight $a/\Lambda$ and match the remaining dummy axis to itself. The dummy has leverage below $\Lambda$ and the other rows have leverage exactly $\Lambda$. Denote the total special probability by $u_t$, so $u_t\to u=2/\Lambda$. Each ordinary label has probability tending to $1/\Lambda$.

\smallhead{Population and sample gains.}
The identity loss $4u_tg b^2$ is asymptotic to $2u\delta^2$. Optimizing changes it by $o(\delta^2)$ at fixed parameters. To see this, split off $z$ in the cross moment $M$. Its other diagonal block is symmetric with least eigenvalue bounded below by some fixed $m_0>0$. The $zz$ entry $u_t((1-g)\delta^2-g b^2)$ is $o(\delta^2)$ and both off-diagonal blocks have norm $O(\delta t)$. For $\Delta=Q-I$ and $\Pi=I-zz^\T$, the other diagonal block contributes at most $-m_0\|\Delta\Pi\|_F^2$ to $2\langle\Delta,M\rangle_F$ by orthogonality. Both off-diagonal parts together contribute $O(\delta t\|\Delta\Pi\|_F)$ since $\|\Pi\Delta z\|=\|z^\T\Delta\Pi\|$. Maximizing this quadratic proves the claim.

If an ordinary label $j$ is missing, a rotation in the $e_j,z$ plane sends $(-t,b)$ to $(-t,-b)$, through angle of magnitude $2\arctan(b/t)$. It fits all $A_-$ rows exactly, costs $O(\delta^2 b^2/t^2)=o(\delta^2)$ per $A_+$ row, and leaves every other observed row unchanged. On complete coverage use identity or flip $z$, whichever is better. Both alternatives use the entire batch.

Pass to the limit in $t$ for fixed $r,\Lambda,k$. In the limiting label experiment let $N$ count special rows, $E$ denote full ordinary coverage and $S_N$ be a sum of $N$ fair signs independent of the labels given $N$. The contribution of a miss weighted by identity loss is the probability of a miss conditional on the first row being special. On $E$, flipping saves $4\delta^2/k$ times the positive part of the excess of minus over plus counts to leading order. Symmetry therefore gives
\[
       F_r\ge p_{n,\Lambda}(k-1)
                +\frac{\E[\ind_E |S_N|]}{ku}.
\]
The limiting experiment is legitimate by summing over finitely many label words and dividing by the population loss asymptotic above.

Now $ku=2h$ diverges, $N/(2h)\to1$ in mean square, and $\Pp(E)\to\exp(-e^{-c})$. The conditional absolute first moment $\E |S_j|/\sqrt j\to\sqrt{2/\pi}$ by the central limit theorem and bounded second moments. Hence $\E[|S_N|\mid N]/\sqrt{2h}\to\sqrt{2/\pi}$ in mean, which also controls the error after multiplication by $\ind_E$. The difference in the two coupon probabilities with $n$ and $r$ labels is $O_c(1/r)$. This proves the lower limit, with the upper order from Theorem~\ref{th:comparison}.
\end{proof}

\section{Finite checks}

The accompanying script \textit{check.py} uses Python and NumPy with seed 413017. The checks below enumerate small discrete experiments in floating-point arithmetic. They test ingredients susceptible to order, rank or dependence errors. The asymptotic conclusions use the proofs above.

\smallhead{Ordered projection products.}
We formed all ordered words in four frames, retaining the order of multiplication. For every word we tested $I-C_m^\T C_m\preceq4S_m$ and counted small eigenvalues. We averaged the determinant at $r+1$ equally spaced values of $z$ in $[0,1]$ and compared with the independently computed coupon generating function. The largest absolute difference over all four experiments was below $2\cdot10^{-15}$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrrr rr@{}}
\toprule
Frame & $r$ & $m$ & Words & $\Pp(\lambda_{\min}\le10^{-5})$ & $p_{r,\Lambda}(m)$\\
\midrule
Coordinate axes   & 3 & 7 & 2,187 & .174211 & .174211\\
Unequal weights   & 3 & 6 & 15,625 & .062319 & .439687\\
Two nearby bases  & 2 & 6 & 4,096 & .031250 & .031250\\
Regular simplex   & 3 & 7 & 16,384 & .046387 & .174211\\
\bottomrule
\end{tabular}
\caption{The eigenvalue is that of the unnormalized sum $S_m$ in Theorem~\ref{th:product}. The final column is the exact coupon probability rounded to six places.}
\label{tab:products}
\end{table}

The coordinate and simplex experiments sample uniformly. The third uses two equally weighted planar orthonormal bases rotated by $10^{-3}$ radians relative to one another. Its probability at tolerance $10^{-10}$ is only $.000977$ to six places. Thus a rank calculation can be substantially more optimistic than the near-singularity calculation. For unequal weights, take the three coordinate vectors and the unit normalizations of $(.3,.9,1)$ and $(1,.17,-.31)$ with probabilities $(.28,.26,.19,.15,.12)$ in that order. Transform each row to $a=A^{-1/2}x/\sqrt\Lambda$ as in Section~\ref{sec:upper}. Here $\Lambda\approx3.769$ and some updates are strict contractions along their observed direction.

For this last frame all ten bases have least Gram eigenvalue above $.01056$. At $10^{-5}$ it suffices to count words with fewer than three distinct labels. With probabilities $q_i$ the exact result is
$\sum_{i<j}(q_i+q_j)^6-3\sum_i q_i^6=.0623193388$.
The worst-leverage comparison misses this improvement because the product identity only uses conditional second moments.

As an additional rational-arithmetic test, we used a history-dependent two-dimensional frame, alternating among three orthogonal bases according to past outcomes. Each step selects a unit vector, its perpendicular scaled by $3/5$, or zero with probabilities $1/4,25/36,1/18$. Enumerating all 729 histories at six steps yields coefficients $1,729/2048,1/64$ in powers of $z-1$, exactly as predicted by \eqref{eq:pgf} for $\Lambda=4$, $\beta=1$.

\smallhead{Residuals dependent on the input.}
On the same five weighted inputs, we enumerated all count vectors for each of four target assignments. Targets were normalized independent Gaussian vectors in dimension five, normalized inputs padded to five coordinates and perturbed by $.01$ times those targets, one common target, and normalized inputs perturbed by independent Gaussian noise of coordinate standard deviation $.6$ in dimension three. For the first three we used $k=12$ and for the fourth $k=10$. These choices yield $3\binom{16}{4}+\binom{14}{4}=6{,}461$ count vectors.

For each count vector we used singular value decomposition for the fit, checked the gain expansion against the direct difference of losses, and tested \eqref{eq:square} and the spectral split when $\lambda_{\min}(hB)>.012$. The gain identity agreed within $3\cdot10^{-15}$, including on rank-deficient samples. Multinomial weighting gave relative gaps $.2122$, $.2093$, $.1003$ and $.1750$ in the listed order. The second example has $L\approx2.2\cdot10^{-5}$, and the third has rank-one $M$. The largest ratio $\E\|ZT^2\|_F^2/(Lh^{-3})$ was below $2.18$. These finite checks give no estimate of the best universal constants.

\smallhead{Two scales of correction.}
For the small-loss construction with $n=3$, $k=6$ and $\Lambda=3$, we enumerated all $6^6$ words. At $\eta=.01$ the total gain ratio was $.629610$ against a limiting lower bound $.629630$. For the unrestricted construction with $n=2$, $r=\Lambda=4$, $k=6$ and $t=.01$ the corresponding values were $.821747$ and $.716797$. The lower bound uses only two competing maps on full coverage. These calculations use direct residuals to avoid subtracting nearly equal nuclear norms.

\smallhead{Counting coupons.}
For Figure~\ref{fig:critical} we used the number $j$ of distinct coupons seen so far. With $r$ named coupons the transition from $j$ to $j+1$ has probability $(r-j)/\Lambda$, and the remaining probability stays at $j$. Starting at zero and iterating for $k-1$ steps avoids cancellation in inclusion-exclusion. At zero offset with $k$ rounded to the nearest integer and $\Lambda=r$, the missing probabilities for $r=64,256,1024$ are respectively $.641930$, $.633652$ and $.632597$, approaching $1-e^{-1}\approx.632121$.

\section{Ridge, centering and batch uncertainty}\label{sec:metrics}

\smallhead{Ridge as a change of metric.}
An ordinary Frobenius penalty on an orthogonal map would be constant. Instead, for fixed population preprocessing, set
\[
 H_\mu=A^{1/2}(A+\mu I)^{-1/2},\quad d_\mu=\tr H_\mu^2,\quad
 \Lambda_\mu=\sup_x x^\T(A+\mu I)^{-1}x,\qquad \mu>0 ,
\]
where the supremum is on the input support. Fit $H_\mu x$ to $y$. Let $L^{(\mu)}$ and $\widehat L^{(\mu)}$ be the population and batch minima, with the latter random. Here $d_\mu\le\Lambda_\mu$. For $0<\delta<1$,
\begin{align}
 0\le L^{(\mu)}-\E\widehat L^{(\mu)}
       &\le 2\sqrt{d_\mu/k},\qquad
 |L^{(\mu)}-L|\le4\sqrt{\mu d_\mu},\label{eq:ridge}\\
 |\widehat L^{(\mu)}-L^{(\mu)}|
       &\le 2\sqrt{d_\mu/k}+
             4\sqrt{\log(2/\delta)/(2k)}
 \quad\text{with probability at least }1-\delta.\nonumber
\end{align}
Indeed the linear squared-norm terms cancel in expectation. For $\widehat M=k^{-1}\sum y_i x_i^\T$,
\[
 \|(\widehat M-M)H_\mu\|_*
 \le\|(\widehat M-M)(A+\mu I)^{-1/2}\|_F\,\|A^{1/2}\|_F .
\]
The first factor has expected square at most $d_\mu/k$, and the second equals one. Shrinking changes each squared error by at most $4\|(I-H_\mu)x\|$, whose mean is at most $4\sqrt{\mu d_\mu}$ by spectral calculus. Changing one row alters the minimum by at most $4/k$, giving the probability bound by bounded differences. A second valid bound on the same deviation, with its own failure probability $\delta$, is
\[
 2\sqrt{d_\mu/k}+
 (1+4\sqrt{\Lambda_\mu})\sqrt{\log(4/\delta)/(2k)}.
\]
Apply bounded differences to the average shrunk squared input norm and to the first Frobenius factor above, of sensitivities $1/k$ and $2\sqrt{\Lambda_\mu}/k$. This version illustrates the roles of average and maximal ridge leverage and need not be smaller. For an orthogonal truncation to the top $j$ input eigenvectors the same proof uses $j$ in place of $d_\mu$ and discarded trace in place of $\mu d_\mu$.

\smallhead{Confidence for one unmodified batch.}
For the original rows $\widehat L=k^{-1}\min_Q\sum_i\|Qx_i-y_i\|^2$, the same sensitivity argument gives $|\widehat L-L_k|\le 4\sqrt{\log(2/\delta)/(2k)}$ with probability $1-\delta$. Thus any upper bound $b$ on the expected relative gap yields a lower confidence bound $(1-b)L-4\sqrt{\log(2/\delta)/(2k)}$ on the observed cost. This may be negative for small $L$. The flat example of Section~\ref{sec:spikes} rules out attributing the worst case solely to heavy tails of the residual loss.

\smallhead{Centering and estimating scales.}
Let $X,Y$ now be population-centered vectors divided by their respective population root mean squared lengths. Assume the original variances are positive and $\|X\|,\|Y\|\le B$ almost surely. Their mean squared lengths equal one. The normalized shape cosine is $s=\|\E YX^\T\|_*$ and the squared shape distance is $2-2s$ under this convention \cite{shape}. For each side $W=X,Y$ set $v_W=k^{-1}\sum\|W_i\|^2-\|\bar W\|^2$ and $W_i'=(W_i-\bar W)/\sqrt{v_W}$ when both variances are positive. The empirical cosine $\widehat s$ is the nuclear norm of the corresponding normalized cross moment. Replacing empirical rows in Lemma~\ref{lem:square} by $(X_i',Y_i')$, and its population moments by those of $(X,Y)$, gives the identical square inequality whenever $B$ in that lemma is invertible. Indeed the objective expansion is pointwise and whitening uses the population input covariance. Centering preserves its range. Independence of the processed rows is lost, so the moment lemma cannot simply be reapplied.

For an explicit alternative let $r$ now denote the rank of $\E XX^\T$ and put
\[
 a=\sqrt{5/(k\delta)},\qquad z=B a+a^2 .
\]
If $z<1$, with probability at least $1-\delta$ the sample variances are positive and
\[
                  |\widehat s-s|\le B\sqrt r\,a+a^2+z .
\]
Indeed $\E\|\bar W\|^2=1/k$ and the variance of each uncentered second-moment average is at most $B^2/k$. The empirical uncentered cross moment has mean squared Frobenius deviation at most $B^2/k$. Apply Markov's inequality to five squared deviations. With the resulting probability each $v_W$ lies in $[1-z,1+z]$, centering changes the cross moment by nuclear norm at most $a^2$, and its uncentered nuclear deviation is at most $B\sqrt r\,a$. Dividing by $\sqrt{v_Xv_Y}$ costs at most $z$, since the normalized cosine is at most one. The result is conservative and applies to resampled centering, unlike the fixed transforms in the next experiment.

\section{A fixed catalogue of language representations}\label{sec:models}

We reuse a paired catalogue already collected in this research program and add a distinct, post hoc held-out comparison. The final hidden vectors of Pythia-70M and Pythia-70M-deduped \cite{pythia} were obtained on an NVIDIA A100-SXM4-40GB, using the final position of the first 2,048 disjoint 96-token windows of WikiText-2 raw test data \cite{wiki}. Each window starts a new context. The two models see the same tokens. Float32 vectors were normalized, archived in binary16, restored to unit length in double precision, centered using the catalogue means, and normalized per row. These transforms stay fixed across draws. Checkpoint hashes, extraction code, archived representations and the executed notebook are included. The experiment studies these two specific backbones and this fixed text. It does not estimate a causal effect of deduplication.

The $512$-dimensional population cost is $L=.524255$. At $\mu=.05/512$, $d_\mu=448.61$ and $\Lambda_\mu=714.37$. We use these quantities only to label the horizontal axis. Theorem~\ref{th:window} is an asymptotic supremum using raw rank and leverage. Replacing them by ridge quantities is a descriptive diagnostic with no universality claim.

Each of 24 independent paths samples catalogue indices with replacement, using nested prefixes of six lengths $k$. We compare the in-sample fit to two alternatives. First, fit on each half, evaluate on the other half and average the two transfers. On a deficient training span, average the unidentified orthogonal completion over Haar measure. Its contribution vanishes, leaving the partial polar factor restricted numerically to singular values above $10^{-11}$ times the largest. Second, use a blocked version of the moment estimator of \cite{shape}. It estimates seven moments from ordered tuples within blocks of at most 64, estimates moment covariance by 50 bootstrap resamples per distinct block size, and fits a zero-intercept degree-seven polynomial on a 500-point grid with equal objective weights. The output is clipped to $[0,2]$. Blocking omits cross-block tuples. The implementation is a resource-constrained comparator and does not reproduce the authors' full estimator.

\begin{figure}[ht]
\centering\includegraphics[width=.94\linewidth]{census/curve.pdf}
\caption{Mean relative discrepancy from the exact catalogue cost. Error bars show 1.96 Monte Carlo standard errors over the fixed catalogue. The held-out read targets transfer loss of a half-batch fit. The moment estimator targets $L$. Only the same-row fit estimates $L_k$ in expectation.}
\label{fig:real}
\end{figure}

At $k=64$ the mean relative discrepancy $1-\mathrm{score}/L$ was $.910$ for same-row scoring, $-2.259$ for held-out scoring and $-1.382$ for the moment estimator. At $k=8192$ the corresponding means were $.042$, $-.087$ and $-.890$. The held-out score avoids reuse optimism at the cost of measuring a fitted map that can transfer poorly. The blocked moment calculation also overestimated $L$ on average. At $k=4096$ the ridge offset was $-.372$ and the fit discrepancy was $.0834$ with Monte Carlo standard error $.00090$. This finite curve does not resemble worst-case coupon behavior at that offset. Monte Carlo errors omit variation across corpora, model pairs and preprocessing choices.

\section{Can a second fit correct the bias?}\label{sec:transfer}

The held-out score and the fitted score err in opposite directions in expectation. Can one exploit this without treating a held-out fit as a population optimum? We give a fixed-law result. It is related to bias reduction by sample splitting and cross-validation \cite{burman}, and second-order singular value analysis \cite{svdir}. The target is the optimal population cost. A test error for a particular training size is a different target.

Write $F_n$ for the random training cost on $n$ pairs. Let $T_n$ be the population cost of the fitted map, evaluated on a fresh pair in conditional expectation. Both use $O(d)$ and the original unit-vector model. Choose any measurable sample optimizer using only its training data and independent randomness. Write $M=\E yx^\T$ in population singular vector bases, so $M=\diag(S,0)$ with $S$ positive diagonal. Use these bases throughout. Put $Z_n=\sqrt n(\widehat M-M)$, where $\widehat M$ is the sample moment. Index 22 denotes the block between the two null spaces. A block of size zero contributes zero.

\begin{theorem}[Training and transfer at a fixed law]\label{th:transfer}
For every fixed law and dimension there is a finite $b\ge0$, independent of the choice among optimizers, such that
\[
 \E T_n=L+b/n+o(n^{-1}),\qquad
 \E F_n=L-\frac{2}{\sqrt n}\E\|(Z_n)_{22}\|_*-b/n+o(n^{-1}).
\]
When $S$ is nonempty and $s$ is its smallest entry, $\E T_n-L\le12/(ns)$. If $M=0$, $T_n=L$ identically.
\end{theorem}
\begin{proof}
The zero case follows directly. Suppose $S$ is nonempty. The set of maximizers within the group is $\mathcal D=\{\diag(I,V):V\in O(d-\rank M)\}$. Let $a(Z)=\max_{D\in\mathcal D}\langle D,Z\rangle_F=\tr Z_{11}+\|Z_{22}\|_*$. Put
\[
 g(Q)=\|M\|_*-\langle Q,M\rangle_F
     =\tfrac12\|(Q-I)M^{1/2}\|_F^2.
\]
For $Q$ maximizing $\langle Q,M+tZ\rangle_F$ with $t>0$, take $D$ nearest in $\mathcal D$. Then
\[
 \|Q-D\|_F^2\le 6g(Q)/s,\qquad
 g(Q)\le t(\langle Q,Z\rangle_F-a(Z))\le t\|Q-D\|_F\|Z\|_F .
\]
Indeed the first column block of $Q-I$ has squared norm at most $2g/s$. The two off-diagonal blocks have equal Frobenius norm. The cost of replacing $Q_{22}$ by a nearest orthogonal matrix is at most $\sum_i(1-\sigma_i(Q_{22})^2)=\|Q_{12}\|_F^2$. Thus $g(Q)\le6t^2\|Z\|_F^2/s$. Since $T_n-L=2g(Q)$ and $\E\|Z_n\|_F^2\le1$, the finite bound follows.

\smallhead{The second-order term.}
Let $\mathcal W$ be the range of the covariance of the vectorized row matrix, viewed as a matrix subspace. Every $Z_n$ lies in $\mathcal W$ almost surely. Fix $Z\in\mathcal W$ at which $Z_{22}$ has maximal rank over this subspace. As $Z'\to Z$ in $\mathcal W$ this rank stays constant. In particular every $D$ attaining $a(Z)$ is a limit of maximizers attaining $a(Z')$. To see this, the partial polar map on positive singular directions is continuous at fixed rank, by the spectral gap from zero. Transport any chosen null-space completion using bases obtained by projecting its two bases and orthonormalizing. This also covers rank zero.

For a tangent matrix $K$ at $D$, meaning $D^\T K$ is skew, put $q(K)=\|K M^{1/2}\|_F^2/2$. Define
\[
 B(Z)=\sup_{\substack{D\in\mathcal D,\ \langle D,Z\rangle_F=a(Z)\\
                         D^\T K+K^\T D=0}}
           \{\langle K,Z\rangle_F-q(K)\}.
\]
We claim that as $t\downarrow0$ and $Z'\to Z$ in $\mathcal W$,
\[
 \frac{\|M+tZ'\|_*-\|M\|_*-t a(Z')}{t^2}\longrightarrow B(Z),
 \qquad \frac{g(Q)}{t^2}\longrightarrow B(Z)
\]
for every maximizing $Q$ at $M+tZ'$. For the first lower bound, approximate a maximizing $D$ for $a(Z)$ by the preceding $D'$ and try $D'\exp(tD^\T K)$. Its first displacement divided by $t$ tends to $K$. Since $(D'-I)M^{1/2}=0$, the exact formula for $g$ gives the claimed lower bound for every candidate. The quotient is bounded above by $6\|Z'\|_F^2/s$ by the two distance inequalities.

Conversely along any sequence pass to a subsequence where nearest points $D'$ converge to $D$ and $(Q-D')/t$ converges to $K$, possible by those bounds. Orthogonality implies tangency. Optimality against the best member of $\mathcal D$ forces $\langle D,Z\rangle_F=a(Z)$. Dropping the nonpositive term $(\langle D',Z'\rangle_F-a(Z'))/t$ bounds the first limsup by $\langle K,Z\rangle_F-q(K)$. Equality follows. Since multiplying this optimizing $K$ by any real scalar is feasible, $\langle K,Z\rangle_F=2q(K)$, so $q(K)=B(Z)$. This proves both limits and attainment without a uniqueness assumption.

The central limit theorem gives a Gaussian limit $Z_\infty$ supported on $\mathcal W$. Its 22 block has maximal rank there almost surely because a nonzero maximal minor is a nonzero polynomial on $\mathcal W$. For maximal rank zero this is automatic. Apply the two sequential limits using a coupling with almost sure convergence, or the extended continuous mapping theorem. For the second limit one may bound arbitrary choices between the smallest and largest $g$ over the compact optimizer set. Both extrema are measurable by compactness and the closed graph. The limits are measurable as limits of the first quotient. Bounded rows and fixed dimension give uniformly bounded fourth moments of $Z_n$. The quadratic domination gives convergence of expectations. Taking $b=2\E B(Z_\infty)$ and using $\E\tr (Z_n)_{11}=0$ proves both statements.
\end{proof}

\smallhead{An explicit coefficient.}
Partition $Z=\left(\begin{smallmatrix}A&X\\Y&E\end{smallmatrix}\right)$. Let $V_0$ be the partial polar factor of $E$ (zero on its kernel), and $P_L,P_R$ the projections onto its left and right null spaces. Write $C=YS^{-1}X$. For positive singular values $s_i$,
\begin{align*}
 2 B(Z)={}&\sum_{i<j}\frac{(A_{ij}-A_{ji})^2}{s_i+s_j}
 +\|S^{-1/2}X\|_F^2+\|Y S^{-1/2}\|_F^2\\
 &-2\langle V_0,C\rangle_F+2\|P_L C P_R\|_* .
\end{align*}
Indeed write $K=D\left(\begin{smallmatrix}H&G\\-G^\T&J\end{smallmatrix}\right)$ with skew $H,J$ and $D=\diag(I,V)$. The $J$ term vanishes since $V^\T E$ is symmetric. Maximizing over each independent entry of $H$ gives the displayed sum. Maximizing over $G$ leaves $\|S^{-1/2}(X-Y^\T V)\|_F^2$ in twice the objective. Complete $V_0$ on the two null spaces to minimize $\langle V,C\rangle_F$. This gives the last two terms. In Gaussian expectation the partial-polar term vanishes by sign symmetry, even for correlated blocks. Cauchy--Schwarz and $\E\|Z_\infty\|_F^2\le1$ give $b\le 2/s$.

For instance, use $(y,x)=(e_1,e_1)$ with probability $1/2$ and $(\pm e_2,e_1)$ or $(\pm e_1,e_2)$ with probability $1/4$ apiece, with equiprobable signs within each choice. Then $E=0$ and the off-diagonal blocks in the Gaussian limit are independent $N(0,1/4)$. The scalar $2B(Z_\infty)=2(|X|+|Y|)^2$ gives $b=1+2/\pi$. Fixing the null completion independently before optimizing would incorrectly give one.

A different check uses $(x,y)=(e_1,c e_1\pm\sqrt{1-c^2}e_2)$ or $(e_2,\pm e_2)$ with equal probabilities and fair signs. Here $b=(1-c^2)/c$ for $0<c<1$. Given $m$ rows of the first kind and sign sums $U,V$ in the two groups, the empirical nuclear norm is $\sqrt{(mc+|V|)^2+(1-c^2)U^2}/n$. The first diagonal entry of a fitted map is $(mc+|V|)$ divided by the square root for $m>0$. At $m=0$ use mean zero for that entry by averaging completions. For $c=.8$ and $n=2{,}048$, binomial summation gives $.43644$ for $n(L-\E F_n)-2\sqrt n\,\E\|(Z_n)_{22}\|_*$ and $.42353$ for $n(\E T_n-L)$, compared with the common limit $.45$.

\smallhead{Two rules with different requirements.}
For even $k$ let $H_k$ denote the average cost of each half's fit on the other half. Its expectation is $\E T_{k/2}$. At full cross rank the combination $W_k=(2F_k+H_k)/3$ therefore has bias $o(1/k)$. At singularity the null-block term can remain. For example with $d=1$, $x=1$ and a fair sign $y$, $L=2$ and $\E W_k-L$ has negative order $k^{-1/2}$. For any fixed law, including singular ones, take even $\ell<k$ with $\ell/k$ tending to a constant strictly between zero and one. Then
\[
                 R_{k,\ell}=(kH_k-\ell H_\ell)/(k-\ell)
\]
has bias $o(1/k)$. Reuse of a prefix is allowed. Neither guarantee is uniform in the singular spectrum. Neither controls the variance cost of linear extrapolation.

For a counterexample to uniform cancellation take a sequence of sign laws with $x=1$ and $\E y=c/\sqrt{k}$, $c>0$. Choosing the wrong sign costs $4c/\sqrt k$. By the central limit theorem for bounded triangular arrays, the probabilities of wrong sign on $k/2$ and $\ell/2$ training rows converge to $\Phi(-c/\sqrt2)$ and $\Phi(-c\sqrt{\rho/2})$ respectively, where $\rho=\lim\ell/k$ and $\Phi$ is the standard normal distribution function. Ties have vanishing probability. The difference between the first limit and $\rho$ times the second is positive for sufficiently small $c$. Thus the extrapolated bias can have order $k^{-1/2}$ along changing laws.

\subsection{A second comparison on the same catalogue}
We chose a further experiment after inspecting the preceding 24 paths. For 32 new resampling paths we use the original catalogue and two stress tests, permuting the target rows within one random quarter or throughout the catalogue. Both permutations were held fixed and preserve the marginals. Each condition has its own full-catalogue optimum $L$. Write $A_k$ for the mean training score on the two halves. The split jackknife $J=2F_k-A_k$ and midpoint $D=(A_k+H_k)/2$ accompany $W_k$. We subsequently added $R$ using the next smaller tested size as $\ell$. We use the numerical rank convention of Section~\ref{sec:models}. These finite-precision estimates need not be exact optimizers. No score was clipped.

\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Pairing & $k$ & $F$ & $H$ & $J$ & $D$ & $W$ & $R$\\
\midrule
Intact & 64 & 0.9101 & 2.2607 & 0.8665 & 0.6535 & 0.1468 & --\\
 & 256 & 0.7068 & 1.5249 & 0.5795 & 0.3454 & 0.0378 & 1.2796\\
 & 1024 & 0.3073 & 0.6290 & 0.0937 & 0.0540 & 0.0089 & 0.3304\\
 & 2048 & 0.1647 & 0.3444 & 0.0209 & 0.0184 & 0.0079 & 0.0669\\
 & 4096 & 0.0836 & 0.1775 & 0.0056 & 0.0076 & 0.0056 & 0.0201\\
 & 8192 & 0.0427 & 0.0878 & 0.0029 & 0.0033 & 0.0029 & 0.0128\\
\midrule
Quarter permuted & 64 & 0.8648 & 1.2450 & 0.8058 & 0.1606 & 0.1615 & --\\
 & 256 & 0.6413 & 0.9258 & 0.5067 & 0.0750 & 0.1189 & 0.8194\\
 & 1024 & 0.2787 & 0.4512 & 0.0916 & 0.0155 & 0.0354 & 0.2930\\
 & 2048 & 0.1516 & 0.2713 & 0.0248 & 0.0121 & 0.0147 & 0.0913\\
 & 4096 & 0.0766 & 0.1507 & 0.0083 & 0.0085 & 0.0081 & 0.0315\\
 & 8192 & 0.0390 & 0.0782 & 0.0046 & 0.0044 & 0.0044 & 0.0132\\
\midrule
All permuted & 64 & 0.8632 & 0.4659 & 0.8034 & 0.2285 & 0.4202 & --\\
 & 256 & 0.6345 & 0.4215 & 0.5013 & 0.1731 & 0.2825 & 0.4067\\
 & 1024 & 0.2943 & 0.2780 & 0.1202 & 0.0952 & 0.1035 & 0.2302\\
 & 2048 & 0.1695 & 0.2023 & 0.0440 & 0.0463 & 0.0455 & 0.1265\\
 & 4096 & 0.0916 & 0.1331 & 0.0148 & 0.0177 & 0.0167 & 0.0639\\
 & 8192 & 0.0483 & 0.0800 & 0.0047 & 0.0060 & 0.0055 & 0.0270\\
\bottomrule
\end{tabular}
\end{center}
\noindent Each entry is the average absolute error divided by $L$. On intact pairs at $k=1{,}024$, the paired mean difference $W$ minus $J$ in this error was $-.08478$ with standard error $.00266$ across resampling paths. At 4,096 it was $.00002$ with standard error $.00110$. With fully permuted pairs at 4,096 it was $.00193$ with standard error $.00004$ in favor of the jackknife. The midpoint performed better than $W$ in several perturbation cells. The two-size transfer rule did poorly despite its asymptotic bias property. These are descriptive comparisons conditional on the two checkpoints, observed texts and permutations. Independent paths are independent draws from a fixed catalogue. They do not measure variability across model pairs or text sources.

\section{Interpretation and unresolved questions}

The coupon curve describes an extremal ratio of expectations. The rare-row example can give zero loss on almost every batch. The constant residual norm example achieves the same limit by exploiting a weak direction on an ordinary batch. Both use small absolute loss. The well-conditioned full-rank theorem and the fixed-loss bound limit the relevance of the worst case to representation comparisons. For the measured catalogue the direct estimate, its uncertainty and the transfer score are more informative than a worst-case asymptotic curve.

The exact finite maximizer remains unknown. At fixed offsets both correction orders are determined, leaving the sharp coefficients unresolved. The updated companion \emph{Conditioning and the critical window for orthogonal refitting}, Theorems 1 and 3, resolves the vanishing criterion for growing leverage in full dimension. For $d=r$ and the full orthogonal group write $\kappa=\lambda_{\max}(A)/\lambda$. Its upper bound for $1-L_k/L$ is a constant times
\[
 \left(h^{-1}+\frac{e^{-h}}{\lambda\Lambda}\right)^{1/2}.
\]
Under $0<L\le\lambda/4$ the exponent improves to one. For $r\to\infty$ with $h=\log r+O(1)$ prescribe exact leverage $\Lambda\ge r$ and $\kappa=K\ge(\Lambda-1)/(r-1)$. The supremum at those parameters tends to zero exactly when $K/\Lambda\to0$. This remains true with $\kappa\le K$, even under a unique population fit, constant residual length and any smaller strictly positive upper cap on $L/\lambda$. This equivalence concerns the worst case. A particular law can have smaller gain. The precise limiting curve at finite positive $K/\Lambda$ remains open. On the spectral side, an exact anisotropic law based only on the mean is impossible. Finding computable bounds that exploit support geometry without enumerating bases is a separate problem.

\begingroup\small
\begin{thebibliography}{99}
\bibitem{burman} P. Burman. \href{https://doi.org/10.1093/biomet/76.3.503}{A comparative study of ordinary cross-validation, v-fold cross-validation and the repeated learning-testing methods}. Biometrika 76, 503--514, 1989.
\bibitem{svdir} L. Zhang, N. Zhang and X. Xiao. \href{https://faculty.dlut.edu.cn/xtxiao/en/lwcg/698624/content/49414.htm}{On the second-order directional derivatives of singular values of matrices and symmetric matrix-valued functions}. Set-Valued and Variational Analysis 21, 557--586, 2013.
\bibitem{schon} P. H. Sch\"onemann. A generalized solution of the orthogonal Procrustes problem. \emph{Psychometrika} 31, 1--10, 1966.
\bibitem{shape} D. A. Pospisil, B. W. Larsen, S. E. Harvey and A. H. Williams. Estimating shape distances on neural representations with limited samples. ICLR 2024. \arx{2310.05742}.
\bibitem{tropp} J. A. Tropp. User-friendly tail bounds for sums of random matrices. \arx{1004.4389}.
\bibitem{erdos} P. Erd\H os and A. R\'enyi. \href{https://static.renyi.hu/renyi_cikkek/1961_on_a_classical_problem_of_probability_theory.pdf}{On a classical problem of probability theory}. \emph{Magyar Tud. Akad. Mat. Kutat\'o Int. K\"ozl.} 6, 215--220, 1961.
\bibitem{comparison} J. A. Tropp. Comparison theorems for the minimum eigenvalue of a random positive-semidefinite matrix. \arx{2501.16578}.
\bibitem{mourtada} J. Mourtada. Exact minimax risk for linear least squares, and the lower tail of sample covariance matrices. \arx{1912.10754}.
\bibitem{inverse} M. Derezi\'nski, Z. Liao, E. Dobriban and M. Mahoney. \href{https://proceedings.mlr.press/v134/derezinski21a.html}{Sparse sketches with small inversion bias}. \emph{PMLR} 134, 1467--1510, 2021.
\bibitem{mss} A. Marcus, D. A. Spielman and N. Srivastava. Finite free convolutions of polynomials. Revised 2019. \arx{1504.00350}.
\bibitem{gao} J. Gao. Quantum union bounds for sequential projective measurements. \arx{1410.5688}.
\bibitem{od} R. O'Donnell and R. Venkateswaran. \href{https://www.cs.cmu.edu/~odonnell/papers/quantum-union-bound.pdf}{The quantum union bound made easy}.
\bibitem{hkpv} J. B. Hough, M. Krishnapur, Y. Peres and B. Vir\'ag. Determinantal processes and independence. \emph{Probability Surveys} 3, 206--229, 2006. \arx{math/0503110}.
\bibitem{pythia} S. Biderman et al. Pythia. A suite for analyzing large language models across training and scaling. ICML 2023. \arx{2304.01373}.
\bibitem{wiki} S. Merity, C. Xiong, J. Bradbury and R. Socher. Pointer sentinel mixture models. ICLR 2017. \arx{1609.07843}.
\bibitem{volume} M. Derezi\'nski, M. K. Warmuth and D. Hsu. \href{https://jmlr.org/papers/v23/19-571.html}{Unbiased estimators for random design regression}. \emph{JMLR} 23(167), 1--46, 2022.
\end{thebibliography}\endgroup
\end{document}